\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.06in]{geometry}
\usepackage{microtype,xcolor}
\definecolor{navy}{RGB}{21,62,99}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
pdftitle={On the equality Br = Br' for regular Noetherian schemes},
pdfauthor={},pdfsubject={Brauer groups, twisted sheaves and Azumaya algebras}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Brp}{\operatorname{Br}'}
\newcommand{\GG}{\mathbf G_m}
\newcommand{\G}{\mathcal G}
\newcommand{\C}{\mathbf C}
\newcommand{\OO}{\mathcal O}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\HH}{\mathcal H\!om}
\newcommand{\EE}{\mathcal E\!xt}
\newcommand{\End}{\mathcal E\!nd}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\fm}{\mathfrak m}
\newcommand{\JJ}{\mathcal J}
\newcommand{\xloc}[1]{\widehat{#1}_x}
\newcommand{\xindexed}[1]{(#1)^\wedge_x}
\newcommand{\op}{\oplus}
\newcommand{\SpecR}{\operatorname{Spec}R}
\newcommand{\Lam}{\Lambda}

\newcommand{\opp}{\mathrm{op}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\supp}{\operatorname{Supp}}
\title{On the equality $\Br=\Brp$ for regular Noetherian schemes}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}

\begin{abstract}
We prove that every class in $H^2_{\et}(X,\mathbf G_m)$ on a regular Noetherian scheme has an Azumaya representative. Starting with a reflexive twisted sheaf having a local free summand at every point, we use two sequences of kernels to increase the number of free summands at a chosen point. Complementary presentations of a sheaf and its dual then produce a twisted vector bundle there. Affine opens and their divisorial boundaries globalize the construction while preserving the locally free locus. We also treat finite scheme covers carrying a module with locally free pushforward, smooth proper algebraic spaces of dimension at most three, and smooth tame Deligne--Mumford stacks whose coarse spaces are schemes. Examples of nonseparated schemes, finite covers and classifying stacks describe the roles of regularity, flatness and stabilizers.
\end{abstract}

\begin{center}
\end{center}

\section{Introduction}\label{general}

Let $X$ be a scheme. The Brauer group $\Br(X)$ consists of Morita equivalence classes of Azumaya algebras on $X$, and the cohomological Brauer group is
\[
    \Brp(X)=H^2_{\et}(X,\GG)_{\tors}.
\]
The splitting gerbe of an Azumaya algebra defines a natural injective map $\Br(X)\to\Brp(X)$. The question of its surjectivity asks whether every torsion cohomology class admits an Azumaya representative.

Grothendieck proved that $H^2_{\et}(X,\GG)$ is torsion when $X$ is regular and Noetherian. He also proved that each class is represented by an Azumaya algebra outside a closed subset of codimension at least three, and hence that the Brauer map is an isomorphism in dimension at most two \cite[Proposition~1.4, Theorem~2.1 and Corollary~2.2]{GrothendieckII}. Gabber's theorem gives $\Br(X)=\Brp(X)$ for every scheme admitting an ample invertible sheaf. De Jong's proof expresses the problem in terms of locally free twisted sheaves \cite[Theorem~1.1 and Lemma~2.14]{dJ}.

Schr\"oer proved Brauer equality for separated geometrically normal algebraic surfaces, including algebraic spaces \cite[main theorem and Remark~3.2]{Schroer}. Mathur established representability outside codimension at least three for separated Noetherian algebraic spaces with a dense regular open, and proved Brauer equality for all separated algebraic surfaces of finite type over a field \cite[Corollaries~2 and~4]{Mathur}. His work also treats higher-dimensional algebraic spaces obtained by contracting curves.

De Jong, Lieblich and Shin constructed locally free twisted sheaves of infinite rank for algebraic spaces with the resolution property or an ample family of line bundles \cite[Theorem~1.1.1]{DLS}.

\begin{theorem}\label{regular}
Let $X$ be a regular Noetherian scheme. Every banded $\GG$-gerbe on $X$ admits a locally free sheaf of weight one and positive finite rank. Consequently,
\[
    \Br(X)=\Brp(X)=H^2_{\et}(X,\GG).
\]
\end{theorem}

The theorem includes nonseparated schemes, regular schemes of mixed characteristic and regular schemes over imperfect fields. The proof uses the dimension of a completed local ring at each stage, so it also applies when the dimensions of the local rings of $X$ are unbounded.

Let $\pi\colon\G\to X$ be a banded $\GG$-gerbe. An Azumaya representative of its class is equivalent to a locally free twisted sheaf of positive rank on $\G$. By Heinloth--Schr\"oer \cite[Theorems~2.5 and~3.1]{HS}, there is a coherent twisted sheaf $G$ whose evaluation ideal
\[
    I(G)=\operatorname{im}(G^\vee\otimes G\longrightarrow\OO_X)
\]
is the unit ideal. On a neutralizing local chart this means that $G$ has a free summand. Taking the double dual makes $G$ reflexive and preserves this property. The problem is then to enlarge its locally free locus.

Fix a closed point $x$ where $G$ is not locally free. After completion and Morita equivalence, its local module has the form $M\oplus\Lambda$, where $\Lambda$ is an Azumaya algebra with division-algebra residue. We construct sheaves with completed module
\[
    M^{\oplus a}\oplus\Lambda^f
\]
for which $f/a$ tends to infinity.

We use two sequences of kernels with the same source multiplicities. Since $M$ has finite projective dimension, their nonfree terms agree after sufficiently many steps. Comparing the remaining free terms gives an extension that increases $f/a$. Once this ratio is large enough, a presentation of $G$ and a presentation of $G^\vee$ give a local extension with free middle term.

To carry out these operations globally, we use finitely many affine opens and the line bundles defined by their divisorial boundaries. The number of source summands depends only on these fixed choices and the initial local module. For a nonseparated scheme an affine open can have an additional boundary of codimension at least two; a retraction and extension of reflexive sheaves handle this part. The affine plane with doubled origin in Example~\ref{doubled_origin} describes this situation explicitly.

The same local construction has several extensions. Theorem~\ref{modulecover} gives a finite-cover criterion: if a regular algebraic space or stack admits a representable finite morphism $p\colon Y\to X$ from a scheme with a basis of affine Cartier complements, and a coherent sheaf $E$ on $Y$ such that $p_*E$ is locally free of positive rank, then every class on $X$ has an Azumaya representative. The proof carries out the kernel construction with perfect complexes on $Y$ and then tensors with $E$ before pushing forward.

For smooth proper algebraic spaces of dimension at most three, Theorem~\ref{properthree} gives representability directly. A projective modification supplies a line bundle with the $H^2$-vanishing needed to prescribe local extension classes. Reflexive sheaves on a regular threefold have only finitely many nonfree points, so these classes can be treated simultaneously.

The relation between Azumaya algebras and quotient stacks was developed by Edidin, Hassett, Kresch and Vistoli \cite[Theorem~3.6]{EHKV}. Kresch and Vistoli related finite flat scheme covers of Deligne--Mumford stacks to Brauer surjectivity \cite[Theorems~1 and~2]{KV}; together with Gabber's theorem, their results give representability for smooth separated generically tame Deligne--Mumford stacks with quasi-projective coarse space, as stated in \cite[Corollary~2.3]{ShinStacks}. Mathur proved corresponding results for tame curves and normal tame surfaces \cite[Theorem~2]{MathurRP}.

In Theorem~\ref{dmtheorem} we treat smooth separated tame Deligne--Mumford stacks of finite type over a field whose coarse moduli spaces are schemes. We use equivariant paired kernels. A Schur functor of the tangent bundle makes the equivariant Euler class an actual representation, so free summands can be compared in the representation ring.

Proposition~\ref{torus} treats gerbes banded by tori that split after a finite \'etale cover. The rank-one case is related to Shin's calculation of the cohomological Brauer group of a torsion $\GG$-gerbe \cite[Theorem~1.2]{Shin}.

The examples at the end of the paper describe the hypotheses of these constructions. The doubled quadric cone of \cite[Corollary~3.11]{EHKV} has a torsion class with no Azumaya representative, and its defining reflexive module has periodic syzygies. For a positive-dimensional complex abelian variety $A$, the smooth classifying stack $BA$ has $\Br(BA)=0$ and $\Brp(BA)\ne0$ \cite[Theorem~4.4]{ShinStacks}.

Section~\ref{prelim} recalls twisted sheaves, finite locally free descent and the local algebra used in the construction. Section~\ref{main} proves Theorem~\ref{regular} and gives its extensions to finite covers, proper algebraic spaces, tame Deligne--Mumford stacks and torus gerbes. Section~\ref{singular} collects the examples and counterexamples and describes the limits of these arguments.

All schemes, algebraic spaces and algebraic stacks are Noetherian and quasi-separated unless stated otherwise. A vector bundle is a locally free sheaf of finite rank, and positive rank means positive rank on every connected component. We use \'etale cohomology for schemes, algebraic spaces and Deligne--Mumford stacks, and fppf cohomology for general algebraic stacks. For $\GG$ these conventions agree whenever both sites are used. Regularity of an algebraic stack is checked on a smooth atlas.

\subsection{Statement on the use of artificial intelligence}

The mathematical arguments and exposition in this manuscript were entirely generated by artificial intelligence. The contributor began investigating the question using ChatGPT approximately two to three months prior to submission. The main result in dimension three was obtained following the release of ChatGPT 6.3 Astra. The contributor subsequently asked AI to extend the result to regular Noetherian schemes, to algebraic spaces and stacks, and to develop examples and counterexamples. A formalization of the arguments is currently being developed.

The contributor has read part of the manuscript prior to submission and intends to return to it when other research commitments permit. Given the extent of the material, a thorough revision may take considerable time. In the meantime, the contributor believes that the results, the proposed framework and the examples may be of interest to the mathematical community and wishes to make the manuscript available in its present form.

\section{Preliminaries}\label{prelim}

\subsection{Twisted sheaves and descent}\label{twisted_descent}

Fix a banded gerbe $\pi\colon\G\to X$ of class $\alpha\in H^2_{\et}(X,\GG)$, locally equivalent to $B\GG$ for the \'etale topology. A twisted sheaf is a coherent sheaf on $\G$ on which the band acts by the standard character, called weight one. We also use the inverse weight for duals. Weight zero descends to the base. On a neutralizing chart, removing the character identifies each fixed weight with ordinary modules. We write $F^\vee$ for the sheaf dual. 

For a positive-rank twisted bundle $E$, the weight-zero algebra $\End(E)$ descends to an Azumaya algebra. Sending an object of $\G$ to its splitting by $E$ induces the identity on the bands, identifying $\G$ with the splitting gerbe of this algebra. We use this sign convention throughout. Conversely, an Azumaya representative supplies the tautological twisted bundle on its splitting gerbe \cite[Lemma~2.14]{dJ}.

A weight-one line neutralizes a gerbe. The splitting-gerbe description also gives injectivity of the Brauer map: a neutral splitting gerbe corresponds to an endomorphism algebra.

The determinant of a twisted bundle of rank $r$ has weight $r$. It trivializes the pushout of $\G$ by the $r$-th power map, so $r\alpha=0$. If the rank varies between connected components, a common multiple of the finitely many ranks annihilates $\alpha$. See \cite{Lieblich}.

We use quasi-coherent direct images on flat charts \cite[Tags 077A and 0GQQ]{Stacks}. A coherent twisted sheaf on a quasi-compact open extends coherently over a Noetherian gerbe. The quasi-coherent direct image is the union of its coherent subsheaves \cite[Tag 0GRF]{Stacks}. By finite generation one restricts to the desired sheaf. Take the given weight summand using diagonalizability.

Duals, kernels, images and cokernels commute with flat base change, as checked on charts. On regular charts double duals are reflexive.

For a twisted sheaf $A$, its evaluation map has weight zero. Its image defines an ideal on $X$, denoted by
\[
 I(A)=\operatorname{im}(A^\vee\otimes A\longrightarrow\OO).
\]

\begin{samepage}
\begin{lemma}[The evaluation ideal]\label{evaluation}
The following properties hold.
\begin{enumerate}
\item On a neutralizing local chart, $I(A)=\OO$ if and only if $A$ has a rank-one free summand.
\item The ideal $I(A)$ commutes with flat base change.
\item If $I(A)=\OO$, then $I(A^{\vee\vee})=\OO$.
\item In an exact sequence $0\to K\to E\to A\to0$, the equality $I(A)=\OO$ implies $I(E)=\OO$.
\end{enumerate}
\end{lemma}
\end{samepage}
\begin{proof}
For the first assertion, a sum of evaluations that equals a unit contains a unit evaluation. The corresponding map to the local ring splits. The converse follows by evaluating on a generator of a free summand; compare \cite[Proposition~2.4]{HS}.

Flat base change commutes with duals and images. A local free summand remains a summand after taking the double dual. It also lifts from the quotient of an extension to its middle term, since it is projective.
\end{proof}

\begin{lemma}[Heinloth--Schr\"oer]\label{start}
On a quasi-separated Noetherian algebraic space any banded $\GG$-gerbe has a coherent twisted sheaf $G$ with $I(G)=\OO$. On a regular base we may take $G$ reflexive.
\end{lemma}
\begin{proof}
The existence assertion follows from \cite[Proposition~2.4 and Theorems~2.5 and~3.1]{HS}. On a regular base, taking the double dual gives a reflexive sheaf and preserves the unit evaluation ideal.
\end{proof}

Representability descends along a representable finite locally free surjection $p\colon Y\to X$ of algebraic stacks: the pushforward of a positive-rank twisted vector bundle on the pullback gerbe is a positive-rank twisted vector bundle on the original gerbe \cite[\S2.15]{dJ}; see also \cite[Lemma~2.1]{ShinStacks}.

Together with Theorem~\ref{regular}, this gives representability on a quotient $[Y/H]$ of a regular scheme by a finite locally free group scheme, since $Y\to[Y/H]$ is an $H$-torsor.

\subsection{Completed local algebra}\label{morita}

Let $x$ be a point of a regular Noetherian scheme $X$, let $(R,\fm,k)$ be its completed local ring and put $d_x=\dim R$. Write $\G_R$ for the base change to $\SpecR$.

\begin{lemma}\label{division}
There is a positive rank twisted bundle $P$ on $\G_R$ for which the ordinary endomorphism algebra $\Lam$ is Azumaya over $R$ and $\Delta=\Lam/\fm\Lam$ is a division algebra over $k$. The functor $\Hom(P,-)$ identifies coherent sheaves of weight one on $\G_R$ with finite right $\Lam$-modules. Under the corresponding functor for $P^\vee$ a dual corresponds to $\Hom_\Lam(-,\Lam)$ as a right $\Lam^\opp$-module.
\end{lemma}
\begin{proof}
Since $R$ is henselian, the class of $\G_R$ has an Azumaya representative by \cite[Corollary~2.5]{GrothendieckII}. Choose the corresponding positive-rank twisted bundle. Its endomorphism algebra is finite free over $R$, and its reduction modulo $\fm$ is a matrix algebra over a division algebra.

Lift a primitive diagonal idempotent of that matrix algebra to the complete endomorphism algebra. Starting with any lift $a$, the iteration $a\mapsto3a^2-2a^3$ preserves its residue, takes an idempotence error in $\fm^s$ to one in $\fm^{2s}$, and changes $a$ by an element of $\fm^s$ times the algebra. The limit is idempotent. Let $P$ be its image. The residue of $\End(P)$ is the chosen division-algebra corner.

The functor $\Hom(P,-)$ and its inverse $N\mapsto N\otimes_\Lam P$ are ordinary matrix Morita equivalence on a neutralizing cover. The composition pairing
\[
             \Hom(P,F)\times\Hom(F,P)\longrightarrow\End(P)
\]
identifies $\Hom(F,P)$ with $\Hom_\Lam(\Hom(P,F),\Lam)$, which gives the assertion about duality.
\end{proof}

Write $\xloc F$ for the completed module under this equivalence, or the dual-weight equivalence if appropriate. Set
\[
        \mu_\Lam(N)=\dim_\Delta N/N\fm,\qquad
        \rho(N)=\frac{\rk_R N}{\rk_R\Lam}.
\]
A completed free summand now means a copy of $\Lam$, or a copy of $\Lam^\opp$ for the inverse weight. We fix a choice of $P$ at each point. For a sheaf of twisted rank $r$ the normalized rank $\rho$ is $r/\rk P$, as one sees after splitting. In rank comparisons at $x$ all twisted ranks are divided by this same positive integer $\rk P$.

\begin{lemma}\label{localalgebra}
Every finite right $\Lam$-module has a minimal finite free resolution of length at most $d_x$. The same holds on the left. In particular $\rho$ is integral, the first syzygy respects direct sums up to isomorphism, and any free cover of a module is a minimal cover plus redundant columns. Write $\Omega_\Lam N$ for the kernel of a minimal cover.
\end{lemma}
\begin{proof}
Since $\Lam$ is finite over the local ring $R$ and its residue is a division algebra, its radical is $\fm\Lam$. Lifts of a basis over $\Delta$ give a minimal surjection from $\Lam^{\mu_\Lam(N)}$ by Nakayama. If $N$ is projective, the kernel splits off and has zero residue. It therefore vanishes, so finite projectives are free.

For a surjection from a free module, choose columns forming a basis modulo the radical and eliminate the other columns by subtraction. Two minimal covers are isomorphic by lifting one through the other and using invertibility modulo the radical. This also proves that their kernels respect direct sums.

A free $\Lam$-resolution is a free $R$-resolution. Its $d_x$-th syzygy is projective over $R$ by regularity \cite[Tag 065U]{Stacks}. An $R$-projective $\Lam$-module is $\Lam$-projective by separability of the Azumaya algebra.

Indeed, let $\sum_i a_i\otimes b_i$ be a separability element, so $\sum_i a_i b_i=1$ and $\sum_i c a_i\otimes b_i=\sum_i a_i\otimes b_i c$. For an $R$-linear splitting $s$ of a right-module surjection, the map $z\mapsto\sum_i s(z a_i)b_i$ is a right-module splitting.

Thus the minimal resolution stops by degree $d_x$, and its alternating ranks show that $\rho$ is integral. Local bundles correspond to finite projectives, which are finite free modules.
\end{proof}

\begin{lemma}[Completed free summands]\label{completed_summand}
Let $F$ be a coherent twisted sheaf. Then $I(F)_x=\OO_{X,x}$ if and only if $\xloc F$ contains a direct summand isomorphic to $\Lam$.
\end{lemma}
\begin{proof}
Suppose $I(F)_x=\OO_{X,x}$. The image of composition through $F$ in $\Hom(P,P)=\Lam$ is all of $\Lam$. This can be checked after faithfully flat neutralization, where the matrix entries of the image are exactly the evaluation ideal.

The nonunits of $\Lam$ form its radical. Thus one composite $P\to F\to P$ over the completion is a unit, and it splits off $P$. Conversely, a summand $\Lam$ gives a summand $P$ under Morita equivalence. After neutralization, $P$ is a vector bundle of positive rank, so Lemma~\ref{evaluation} gives the unit evaluation ideal.
\end{proof}

The argument of Lemma~\ref{division} and the test in Lemma~\ref{completed_summand} also apply over a singular Noetherian completed local ring. Regularity is used in Lemma~\ref{localalgebra} to bound the projective dimension.

\subsection{Morphisms and extensions on an affine base}

\begin{lemma}\label{affext}
Over a Noetherian affine scheme $U=\Spec A$, Hom and Yoneda $\Ext^1$ of two coherent twisted sheaves of the same weight are finite $A$-modules and commute with flat base change to Noetherian affines. An extension with locally free quotient splits.
\end{lemma}
\begin{proof}
Take an affine faithfully flat \'etale cover $V\to U$ neutralizing the gerbe, using a finite disjoint union if necessary. On $V$ and its iterated fibre products over $U$, the assertions for ordinary modules follow from free resolutions with finite terms. Changing neutralization tensors both arguments with the same line bundle, preserving Hom and $\Ext^1$. These modules therefore descend to finite $A$-modules $M_0,M_1$. The coherence isomorphisms on triple overlaps act trivially because the weights agree. Ordinary descent gives the Hom assertion.

For a section of $M_1$, choose a representing extension over $V$. Its two pullbacks to the double overlap have the same class, so choose an isomorphism inducing the identity on the ends. Automorphisms of an extension fixing its ends form the additive group of maps from the quotient to the kernel, via $u\mapsto1+\mathrm{inclusion}\circ u\circ\mathrm{projection}$. By associativity, the failure of the chosen isomorphisms to compose on triple overlaps is a \v Cech two-cocycle for $M_0$.

The augmented faithfully flat \v Cech complex of a module is exact. After the faithfully flat base change to $V$, the cover has a section and the complex is contractible. We can therefore adjust the isomorphisms by a one-cochain to achieve descent. The descended extension is unique up to equivalence because the same complex has zero first cohomology.

Hence $M_1$ computes Yoneda $\Ext^1$, compatibly with addition by the construction of the Baer sum. The calculation commutes with flat base change because it does so on the neutral cover. If the quotient is locally free, $M_1$ vanishes on that cover, so the extension splits.
\end{proof}

\section{The main theorem}\label{main}

Let $X$ be a regular Noetherian scheme and let $\G\to X$ be a banded $\GG$-gerbe of class $\alpha$. The integral components of $X$ are disjoint, open and closed, so we may work on one integral component. We use the following inductive statement.

\begin{proposition}[Enlarging the bundle locus]\label{enlarge}
Let $G$ be a reflexive twisted sheaf with $I(G)=\OO_X$, let $W$ be its bundle locus and let $x\notin W$ be closed. There exists a reflexive twisted sheaf $G'$ with $I(G')=\OO_X$ that is a bundle on $W$ and at $x$.
\end{proposition}
\begin{proof}[Proof of Theorem~\ref{regular}, assuming Proposition~\ref{enlarge}]
Choose $G$ as in Lemma~\ref{start}. Its nonfree locus is closed. If this locus is nonempty, it contains a closed point, and Proposition~\ref{enlarge} strictly decreases it. Noetherian induction therefore produces a twisted vector bundle. Its evaluation ideal is the unit ideal, so its rank is positive everywhere.
\end{proof}

We first establish the globalization and interpolation statements, and then prove Proposition~\ref{enlarge} in \S\ref{generalfinish}.

\subsection{Affine boundaries and interpolation}\label{local}

For sheaves $B,T$ of the same weight use the ordinary coherent sheaf
\begin{equation}\label{image}
 \JJ(B,T)=\operatorname{im}\big(B^\vee\otimes T\to\HH(B,T)\big).
\end{equation}
On a neutralizing local chart its elements are precisely the maps factoring through finite free modules, by writing a tensor as a sum of simple tensors. On the bundle locus of $B$ it is the full Hom sheaf. Twists by ordinary line bundles are always pulled back from the base.

\begin{lemma}\label{retract}
Let $U$ be a nonempty affine open of $X$, let $D$ be the sum of the codimension-one components of $X\setminus U$, and put $V=X\setminus\supp D$. Then $D$ is effective Cartier. There is a retraction $g\colon V\to U$ inducing isomorphisms
\[
             \OO_{U,g(y)}\xrightarrow{\ \sim\ }\OO_{V,y}
                      \qquad (y\in V).
\]
In particular $g$ is flat. The complement of $U$ in $V$ has codimension at least two.
\end{lemma}
\begin{proof}
Regular local rings are factorial \cite[Tag~0FJH]{Stacks}, so $D$ is Cartier. By its definition, $V\setminus U$ has codimension at least two. Hartogs extension \cite[Tag~0EBJ]{Stacks} gives $\Gamma(V,\OO)=\Gamma(U,\OO)$ and hence a retraction $g\colon V\to U$.

For $y\in V$, regard $A=\OO_{U,g(y)}\subset B=\OO_{V,y}$ as subrings of the common function field. This local inclusion induces the identity on that field. We show that $A=B$.

Write $z\in B$ as $p/q$ with coprime $p,q\in A$. If an irreducible $\lambda\in A$ divides $q$, it is a nonunit in $B$. A minimal prime $\mathfrak q$ over $\lambda B$ has height one by the principal ideal theorem. The corresponding point of $V$ lies in $U$, since $V\setminus U$ has codimension at least two.

The retraction is the identity at this point. Hence $\mathfrak q\cap A$ is its height-one prime in $\Spec A$, and $\mathfrak q\cap A=(\lambda)$. But $p=qz\in\mathfrak q$, contrary to coprimality. Therefore $q$ is a unit and $z\in A$.
\end{proof}

\begin{remark}\label{double}
If $X$ is separated, composing $g$ with $U\to V$ gives the identity by density and separatedness, so $V=U$. This last argument uses only normality, affineness of $U$ and separatedness once the divisorial boundary has been removed.
\end{remark}

Example~\ref{doubled_origin} describes the codimension-two boundary for the affine plane with doubled origin.

\begin{lemma}[Transport over the larger open]\label{transport}
For $U,V,g$ as above there exists a band-preserving equivalence $\G|_V\simeq g^*(\G|_U)$ inducing the identity up to isomorphism on $U$. Relative to this equivalence every reflexive twisted sheaf on $V$ is the pullback of its restriction to $U$, compatibly with all maps between such sheaves. The same conclusion holds for a cokernel of such a map, and for the image sheaf $\JJ$ of \eqref{image} when both arguments are reflexive.
\end{lemma}
\begin{proof}
The difference gerbe has class $\alpha|_V-g^*(\alpha|_U)$ and is neutral on $U$. Extend a weight-one line from $U$ coherently, then take its weight-one summand and double dual. A rank-one reflexive module over a regular local ring is invertible, so this gives a weight-one line on the difference gerbe. The two gerbes are therefore band-preservingly equivalent.

The restriction of this equivalence to $U$ differs from the identity by a line bundle on $U$. Composing with the pullback of its inverse gives the required normalization.

The map $g$ is flat and induces isomorphisms of local rings, so it preserves reflexive sheaves. A reflexive sheaf on $V$ and the pullback of its restriction to $U$ agree on $U$. Hartogs extension gives a unique extension of this identification to $V$.

The same applies to morphisms. A local presentation expresses a Hom sheaf with reflexive target as a kernel between finite sums of a reflexive module, with torsion-free image. The depth lemma makes this Hom sheaf reflexive. Formation of cokernels and of the image defining $\JJ$ commutes with flat pullback.
\end{proof}

\begin{lemma}\label{globalize}
Let $U,V,D$ be as in Lemma~\ref{retract}. Suppose $H$ is reflexive and $F$ is reflexive or a cokernel of a map between reflexive sheaves, of the same weight as $H$. Any extension of $F|_U$ by $H|_U$ is the restriction of an extension on $X$ of $F$ by $H(mD)$ for some $m\ge0$. Also, a section on $U$ of $\JJ$ as in Lemma~\ref{transport} extends to a section of $\JJ(mD)$ for some $m$.
\end{lemma}

\begin{proof}
Pull the extension or section back to $V$ using Lemma~\ref{transport}. The inclusion $j\colon V\to X$ is affine since its complement is the support of a Cartier divisor. We also write $j$ for the base change to the gerbe. Localization on affine charts gives
\[
              j_*j^*P=\varinjlim_{m\ge0}P(mD).
\]
This proves the assertion about sections by finite presentation of $\OO_X$ and quasi-compactness and quasi-separatedness of $X$.

Write $0\to H|_V\to E_V\to F|_V\to0$ for the extension on $V$. Push it forward by the affine immersion and pull back the sequence along $F\to j_*(F|_V)$. This gives
\[
   0\longrightarrow j_*(H|_V)\longrightarrow
   P=j_*E_V\times_{j_*(F|_V)}F\longrightarrow F\longrightarrow0 .
\]
By coherent approximation and finite generation, choose a coherent subsheaf $P_0\subset P$ that surjects onto $F$ and restricts to $E_V$. Take its summand of the prescribed weight and put $Q=\ker(P_0\to F)$.

The map $Q\to j_*(H|_V)$ factors through $H(mD)$ for some $m$. Indeed $Q$ is finitely presented, and Hom from $Q$ commutes with the displayed filtered colimit. This can be checked using an affine smooth atlas and its quasi-compact quasi-separated overlap, since filtered colimits commute with finite equalizers.

Push out $0\to Q\to P_0\to F\to0$ along $Q\to H(mD)$. On $V$, this map identifies the kernels of the two extensions, so the pushout restricts to the given extension.
\end{proof}

When $U=V$ the proof uses no transport and works with arbitrary coherent ends of the extension and any ordinary coherent sheaf of sections. In particular this version works for affine Cartier complements on singular schemes.

For the next two lemmas take $x$ closed. Fix an affine neighbourhood $U$ of $x$ and its divisorial boundary $D$. Lemmas~\ref{division} and~\ref{affext} identify completion of the affine Hom and $\Ext^1$ modules with the corresponding groups over $\Lam$. Thus we may match their elements modulo $\fm$ by maps and extensions on $U$. Here reduction modulo $\fm$ is taken in the Hom or Ext module over the completed local ring.

\begin{lemma}[Changing the kernel]\label{swap}
Suppose $0\to L\to C\to F\to0$ is given and exact on a neighbourhood of $x$, with $L,C,F$ defined globally. Suppose $H,F$ meet the hypotheses of Lemma~\ref{globalize} and $\xloc H\simeq\xloc L\op\Lam^v$. Then there is a global extension of $F$ by $H(mD)$ whose completed middle module is $\xloc C\op\Lam^v$.
\end{lemma}
\begin{proof}
Approximate the inclusion of the first summand modulo $\fm\Hom_\Lam(\xloc L,\xloc H)$ by a map $L|_U\to H|_U$. Its completed first projection is invertible by Nakayama and the Hopfian property of finite modules over Noetherian rings. Inverting that projection and subtracting the second component takes the map to the inclusion by an automorphism of its target.

Choose a principal open $U_a$ about $x$ where the row is exact. Push out there by the map just chosen. Over the completion this adds precisely the free complement $\Lam^v$ to the middle term. By Lemma~\ref{affext} a power of $a$ times this extension class comes from $U$. Multiplication is pushout by that power on the kernel, an automorphism at $x$. Apply Lemma~\ref{globalize} to extend the actual class over $U$. Only the fixed line $\OO_X(D)$ and its powers are used.
\end{proof}

\begin{lemma}[Preserving freeness]\label{tor}
Suppose $K,F$ meet the kernel and quotient hypotheses of Lemma~\ref{globalize}. If there is an exact sequence
\[
           0\to\xloc K\to\Lam^v\to\xloc F\to0 ,
\]
there is a global extension of $F$ by $K(mD)$ with middle term free at $x$.
\end{lemma}
\begin{proof}
Match the local class modulo $\fm\Ext^1_\Lam(\xloc F,\xloc K)$ and globalize as above. The following test also works over a singular completed base ring. For a free middle term the maps
\[
 \Tor_2^\Lam(\xloc F,\Delta)\to\Tor_1^\Lam(\xloc K,\Delta),
 \qquad
 \Tor_1^\Lam(\xloc F,\Delta)\to\xloc K\otimes_\Lam\Delta
\]
are respectively surjective and injective. They depend linearly on the class modulo $\fm$. To see this, represent a class by a map $\Omega\xloc F\to\xloc K$ and use naturality of the connecting maps under pushout. The induced maps are additive and their targets are annihilated by $\fm$.

The lifted class therefore has the same surjectivity and injectivity properties. Exactness gives $\Tor_1^\Lam(\xloc E,\Delta)=0$. The kernel of a minimal free cover of $\xloc E$ then has zero residue and vanishes by Nakayama.
\end{proof}

Example~\ref{extapprox} compares the two interpolation statements: one preserves the completed middle module, and the other preserves its freeness.

\subsection{Paired kernels and local freeness}\label{generalfinish}

Fix $G,W,x$ as in Proposition~\ref{enlarge}. Choose a finite affine cover $U_1,\ldots,U_\ell$ with $x\in U_1$, and let $D_i$ be the divisorial boundary of $U_i$. We keep this cover fixed throughout the construction at $x$.

Choose a finite cover $W_1,\ldots,W_s$ of $W$ such that each $W_j$ is principal in some $U_i$ and trivializes every $\OO_X(D_i)$. Such a cover exists by shrinking to principal neighbourhoods and using quasi-compactness of $W$. All line bundles used below are integral powers of these fixed boundary lines.

\begin{lemma}[Projection construction]\label{projection}
Let $B,T$ be reflexive sheaves of the same weight, locally free on $W$. Write $\xloc B=Z\op\Lam^f$. Suppose $t\ge1$ satisfies $tf\ge\mu_\Lam(\xloc T)$ and on each $W_j$ fix a decomposition
\[
              B^{\op t}|_{W_j}\simeq T|_{W_j}\op Q_j.
\]
Set $e=1+(s+1)t$. There is a map $\phi\colon C=\bigoplus_{\nu=1}^e (B\otimes A_\nu)\to T$ using integral powers $A_\nu$ of the fixed lines, surjective on $W$ and at $x$. The last component is the zero map from an untwisted copy of $B$. Its kernel $K$ is reflexive and satisfies
\begin{align*}
 K|_{W_j}&\simeq Q_j\op (B|_{W_j})^{\op(e-t)},\\
 \xloc K&\simeq Z^{\op e}\op\Omega_\Lam(\xloc T)
                  \op\Lam^{ef-\mu_\Lam(\xloc T)} .
\end{align*}
An automorphism of the completed source takes the map to $(0,p)$ with $p\colon\Lam^{ef}\to\xloc T$ surjective. The inverse weight uses $\Lam^\opp$.
\end{lemma}
\begin{proof}
Under completed Morita equivalence, $\JJ$ consists of maps factoring through finite free $\Lam$-modules. Compare its image with the image of composition through sums of $P$. After faithfully flat neutralization, $P$ is a vector bundle of positive rank and both images consist of sums of maps factoring through a line. Images and Hom commute with flat base change, so this equality descends.

Take one block of $t$ maps for $x$ on $U_1$. The restriction of the completed $\JJ$ to maps from the chosen $\Lam^f$ is onto, by extension by zero on $Z$. The sections on $U_1$ surject onto the residue of the completed image module as $x$ is closed. We can therefore choose the $t$ maps so their restriction to $\Lam^{tf}$ surjects modulo the radical, hence surjects onto $\xloc T$.

Extend the sections of $\JJ$ from $U_1$ by Lemma~\ref{globalize}. A section of $\JJ(mD_1)$ gives a morphism $B(-mD_1)\to T$.

For each $W_j$ use a separate block of $t$ maps. On $W_j$ take the chosen projection $B^{\op t}\to T$. These maps are sections of $\JJ$ there since $B$ is locally free. Write $W_j=(U_i)_a$. Multiply by a common power of $a$ to extend the sections to $U_i$, then extend using Lemma~\ref{globalize} with $D_i$. The scalar is invertible on $W_j$.

Add one zero map from $B$. On each $W_j$ its own block is a split projection up to a unit. Trivialize the twisting lines and subtract the remaining columns using its section. This gives the asserted kernel on $W_j$.

All columns still factor through finite free modules on completion at $x$. Write the map as $(q,p)$ on $Z^{\op e}\op\Lam^{ef}$. Since $p$ surjects, the factorization gives $q=pw$. The source change $(v,z)\mapsto(v,z-wv)$ gives $(0,p)$. Removing redundant columns from $p$ yields the kernel formula by Lemma~\ref{localalgebra}.

Finally $K$ is reflexive. It is a kernel between reflexive sheaves with torsion-free image. On regular charts the depth lemma gives depth at least two in local dimension at least two, and it is torsion-free everywhere.
\end{proof}

Write $\xloc G=M\op\Lam$. We maintain a reflexive sheaf $B$ with $I(B)=\OO_X$ and
\[
   \xloc B=M^{\op a}\op\Lam^f,\qquad f\ge a\ge1,\qquad
   B|_{W_j}\simeq(G|_{W_j})^{\op n_B}\quad(1\le j\le s).
\]
Initially $B=G$ and $a=f=n_B=1$.

\begin{proposition}\label{step}
There is an integer $e>0$, independent of $a,f,n_B$, for which one can replace $B$ by a sheaf as above with new data
\[
        a'=ea,\qquad f'=ef+b,\qquad n_{B'}=(e+1)n_B,
        \qquad b=\rho(\xloc B)=a\rho(M)+f .
\]
\end{proposition}
\begin{proof}
Fix even $h>d_x$ with $h\ge2$. Set $K_0=B$, $L_0=0$, $M_j=\Omega_\Lam^j M$, $p_j=\mu_\Lam(M_j)$ and $e_0=1$. At step $i=1,\ldots,h$ put
\begin{equation}\label{uniformregular}
 t_i=1+e_{i-1}+\sum_{j=0}^{i-1}e_{i-1-j}p_j,
 \qquad e_i=1+(s+1)t_i.
\end{equation}
Apply Lemma~\ref{projection} twice with source sheaf $B$ and $t=t_i$ to form the rows
\begin{equation}\label{rows}
\begin{aligned}
 0&\longrightarrow K_i\longrightarrow C_i\longrightarrow K_{i-1},\\
 0&\longrightarrow L_i\longrightarrow D'_i\longrightarrow L_{i-1}.
\end{aligned}
\end{equation}
Both sources are sums of $e_i$ twists of $B$. Each row defines its kernel globally and is right exact on $W$ and near $x$. For $i\ge1$ each kernel contains the last $B$ as a direct summand.

To verify the construction by induction, the restrictions of $K_i,L_i$ to each $W_j$ are direct powers of $B|_{W_j}$ with multiplicities
\begin{equation}\label{powers}
  k_0=1,\quad l_0=0,\qquad k_i=e_i-k_{i-1},\quad l_i=e_i-l_{i-1}.
\end{equation}
Indeed the preceding multiplicities are at most $e_{i-1}\le t_i$, so we can use coordinate projections. At $x$ the kernel formula for either target $T$ gives
\[
      M^{\op a e_i}\op\Omega_\Lam(\xloc T)
                    \op\Lam^{e_i f-\mu_\Lam(\xloc T)} .
\]
Since syzygies respect direct sums and kill free terms, iteration gives
\begin{equation}\label{expansions}
\begin{aligned}
 \xindexed{K_i}&\simeq
   \left(\bigoplus_{j=0}^{i-1}M_j^{\op a e_{i-j}}\right)
                 \op M_i^{\op a}\op\Lam^{u_i},\\
 \xindexed{L_i}&\simeq
   \left(\bigoplus_{j=0}^{i-1}M_j^{\op a e_{i-j}}\right)
                 \op\Lam^{v_i},
\end{aligned}
\end{equation}
where $0\le u_i,v_i\le e_i f$. Free summands inside $M_j$ are left there. At step $i$ the formulas through $i-1$ give
\[
 \mu_\Lam(\xloc T)\le
       a\sum_{j=0}^{i-1}e_{i-1-j}p_j+e_{i-1}f\le t_i f .
\]
At $i=1$ this follows directly from the starting targets. This proves both requirements of the projection lemma and the inductive formulas simultaneously.

Taking normalized ranks at $x$ in \eqref{rows} yields $\rho(\xindexed{K_i})-\rho(\xindexed{L_i})=(-1)^ib$. By Lemma~\ref{localalgebra} we have $M_h=0$. Since $h$ is even, \eqref{expansions} gives $u_h-v_h=b$ and consequently
\[
                  \xindexed{K_h}\simeq\xindexed{L_h}\op\Lam^b.
\]
The decomposition follows by comparing the free multiplicities in the displayed direct sums. Apply Lemma~\ref{swap} to the second row at step $h$ with $H=K_h$ and $U=U_1$. We get
\begin{equation}\label{growthseq}
 0\longrightarrow K_h(mD_1)\longrightarrow E
                         \longrightarrow L_{h-1}\longrightarrow0,
 \qquad \xloc E\simeq(\xloc B)^{\op e_h}\op\Lam^b .
\end{equation}
The extension is defined on all of $X$. Since $h-1\ge1$, its quotient contains the reserved summand $B$. Thus $I(E)=\OO_X$ by Lemma~\ref{evaluation}. On each $W_j$, the twist is trivial and the extension splits by Lemma~\ref{affext}. The identity $k_h-l_h=1$ gives $k_h+l_{h-1}=e_h+1$, so $E|_{W_j}$ is a sum of $e_h+1$ copies of $B|_{W_j}$.

The module $M$ is reflexive, being a summand of the completion of $G$. Taking $B'=E^{\vee\vee}$ preserves the descriptions at $x$ and on $W$, as well as the unit evaluation ideal. The asserted recurrence holds with $e=e_h$.
\end{proof}

\begin{corollary}\label{unbounded_summands}
For every $v\ge0$, there is a reflexive twisted sheaf $B$ with $I(B)=\OO_X$, $\xloc B\simeq M^{\op a}\op\Lam^f$ and $B|_{W_j}\simeq(G|_{W_j})^{\op n_B}$, where
\begin{equation}\label{powerratio}
 a=e^v,\qquad n_B=(e+1)^v,\qquad
 \frac{f}{a}=(\rho(M)+1)(1+1/e)^v-\rho(M).
\end{equation}
In particular, $n_B/a$ and $f/a$ tend to infinity.
\end{corollary}
\begin{proof}
Start with $B=G$ and apply Proposition~\ref{step} $v$ times. The formulas follow by induction from $a'=ea$, $n_{B'}=(e+1)n_B$ and $f'=ef+a\rho(M)+f$.
\end{proof}

\begin{lemma}[Complementary presentations]\label{complementary_presentations}
Let $N$ be a reflexive finite right $\Lam$-module and put $N^*=\Hom_\Lam(N,\Lam)$. Suppose
\[
 p\colon\Lam^z\longrightarrow N,\qquad
 p'\colon(\Lam^\opp)^z\longrightarrow N^*
\]
are surjective. If $H=\ker p$ and $J=\coker((p')^*)$, there is an exact sequence
\[
 0\longrightarrow N\op H\longrightarrow\Lam^{2z}
        \longrightarrow N\op J\longrightarrow0.
\]
\end{lemma}
\begin{proof}
The first presentation and the dual of the second give
\begin{equation}\label{complement}
\begin{aligned}
 0&\longrightarrow H\longrightarrow\Lam^z\xrightarrow{p}N
                                                 \longrightarrow0,\\
 0&\longrightarrow N\xrightarrow{(p')^*}\Lam^z\longrightarrow J
                                                 \longrightarrow0,
\end{aligned}
\end{equation}
where reflexivity identifies $N$ with $N^{**}$. Take their direct sum and permute the summands.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{enlarge}]
Set $q=s+2$ and $g=\xloc G$, and write $g^*=\Hom_\Lam(g,\Lam)$. Put
\[
    m_0=\max\{\mu_\Lam(g),\mu_{\Lam^\opp}(g^*)\}.
\]
By \eqref{powerratio} choose $v$ large enough that
\[
               n_B\ge qa,\qquad u=f-a\ge qa m_0.
\]
Write $\xloc B=g^{\op a}\op\Lam^u$ and set $T=G^{\op qa}$, $N=\xloc T$, $z=qu$. Apply Lemma~\ref{projection} to $(B,T)$ and to $(B^\vee,T^\vee)$ with $t=1$, designating $\Lam^u$ and its dual as the free parts. Each $W_j$ admits the required projection from $n_B$ copies of $G$ to $qa$ copies and its dual. The generator bounds hold by the choice of $u$.

The resulting maps $\phi\colon C\to T$ and $\psi\colon D'\to T^\vee$ each have $q$ source summands. Define globally
\[
        K=\ker\phi,\qquad
        F=\coker\big(T=T^{\vee\vee}\xrightarrow{\psi^\vee}
                                      (D')^\vee\big).
\]
Both are bundles on $W$. The reserved zero component of $\psi$ gives a summand $B=B^{\vee\vee}$ in $F$. Moreover $K$ is reflexive and $F$ is a cokernel between reflexive sheaves.

After independent source changes the completed maps are
\[
 N\op\Lam^z\xrightarrow{(0,p)}N,\qquad
 N^*\op(\Lam^\opp)^z\xrightarrow{(0,p')}N^*,
\]
with $p,p'$ surjective. The choice of $qa$ makes the first summands equal to the targets. Set $H=\ker p$ and $J=\coker((p')^*)$. Then $\xloc K\simeq N\op H$ and $\xloc F\simeq N\op J$. Lemma~\ref{complementary_presentations} gives
\[
             0\to\xloc K\to\Lam^{2z}\to\xloc F\to0.
\]
By Lemma~\ref{tor}, there is an extension of $F$ by a twist of $K$ whose middle term is free at $x$. It is locally free on $W$, and its evaluation ideal is the unit ideal because $F$ contains $B$. Its double dual is the required $G'$.
\end{proof}

\subsection{Finite covers and perfect complexes}\label{extensions}

The next criterion allows a finite scheme cover carrying a coherent module with locally free pushforward. We use perfect complexes to retain the homology of a nonflat pullback.

\begin{theorem}\label{modulecover}
Let $X$ be a regular algebraic space or regular algebraic stack. Suppose $p\colon Y\to X$ is representable and finite, $Y$ is a scheme with a basis of affine opens that are complements of effective Cartier divisors, and $Y$ has a coherent sheaf $E$ such that $p_*E$ is locally free of positive rank everywhere. Then every class in $H^2_{\mathrm{fppf}}(X,\GG)$ is represented.
\end{theorem}

The hypothesis on $p_*E$ implies that $p$ is surjective. With $E=\OO_Y$, the theorem allows a singular finite locally free covering scheme. We first establish the statements about perfect complexes needed in the proof.

Fix a banded $\GG$-gerbe on $X$ and its pullback to $Y$. We use the same notation for maps and ordinary sheaves after base change to these gerbes. All complexes below are twisted perfect complexes. We use cohomological indexing and write $B^\vee$ for the derived dual and $\operatorname{fib}(v)=\operatorname{Cone}(v)[-1]$. A complex is nonpositive if its positive cohomology sheaves vanish. A bundle is a vector bundle concentrated in degree zero. Put
\[
             A(B)=p_*\mathcal H^0(B\otimes^{\mathbf L} E).
\]

\begin{lemma}\label{derived_interpolation}
Let $B,T$ be perfect complexes of the same weight on the gerbe over $Y$. Their derived Hom complex descends to a perfect complex $C(B,T)$ on $Y$, and
\[
       \Hom(B,T[j])=\mathbb H^j(Y,C(B,T)).
\]
On an affine open, these groups are finite modules and commute with flat localization and completion. If $U=Y\setminus\supp D$ is an affine Cartier complement, then
\[
 \varinjlim_m\Hom(B,T(mD)[j])=\Hom(B|_U,T|_U[j]).
\]
At a point of $U$, a finite tuple in the residue of a completed morphism module can be lifted from $U$ after multiplication by a common nonzero residue scalar.
\end{lemma}
\begin{proof}
The complex $B^\vee\otimes^{\mathbf L}T$ has weight zero. Push it forward along the gerbe and consider the adjunction map from the pullback. On neutralizing charts, taking weight-zero invariants is exact and has no higher direct images. The adjunction map is therefore an isomorphism, and the descended complex $C(B,T)$ is perfect. On an affine open, hypercohomology is the section module of $\mathcal H^jC(B,T)$. Computing on neutralizing charts proves finiteness and compatibility with flat base change.

For an ordinary coherent sheaf, localization along $D$ is the filtered colimit of its twists by $mD$. The open immersion $U\to Y$ is affine, and quasi-coherent cohomology commutes with filtered colimits. Apply the bounded hypercohomology spectral sequence to obtain the second formula. Thus a morphism, including a connecting morphism, on $U$ extends after twisting its target. At a nonclosed point, clearing a common denominator in a finite module gives the last assertion.
\end{proof}

At a point $y\in Y$, let $(R,\fm)$ be the completed local ring and let $\Lam$ be the Azumaya algebra of Lemma~\ref{division}, with division residue algebra $\Delta$. The Morita equivalence extends to perfect complexes, and duality becomes derived $\Lam$-duality. We write $\widehat B_y$ for the corresponding completed complex. The following lemma does not require $R$ to be regular.

\begin{lemma}\label{derived_minimal}
Every perfect $\Lam$-complex has a bounded minimal free model. A morphism between perfect complexes is an isomorphism if its derived reduction modulo $\fm$ is an isomorphism. For a nonpositive perfect complex $N$, put $\mu(N)=\mu_\Lam(\mathcal H^0N)$ and
\[
     \Omega N=\operatorname{fib}(\Lam^{\mu(N)}\to N),
\]
where the map is given by the degree-zero term of a minimal model. Then $\Omega$ respects direct sums, removes free summands in degree zero and vanishes after sufficiently many iterations. If $\Lam^v\to N$ is surjective on $\mathcal H^0$, its fibre is $\Omega N\op\Lam^{v-\mu(N)}$.

Suppose that a morphism $L\to L\op\Lam^b$ agrees with a nonzero scalar multiple of the standard inclusion modulo $\fm\Hom(L,L\op\Lam^b)$. An automorphism of its target takes it to the standard inclusion. Furthermore, if the fibre of $F\to K[1]$ is free in degree zero, the same holds for a connecting morphism with the same residue up to a nonzero scalar.
\end{lemma}
\begin{proof}
Finite projective $\Lam$-modules are free by the radical argument in Lemma~\ref{localalgebra}. In a bounded free model, split off a contractible pair whenever a differential has a unit entry. The resulting differentials have entries in $\fm\Lam$, so derived tensor product with $\Delta$ reads off the terms of the model with zero differentials. Apply this observation to the cone of a morphism to prove the isomorphism criterion.

A nonpositive complex has a minimal model with no positive terms, by Nakayama at its top degree. Taking $\Omega$ deletes the degree-zero term and shifts the lower terms up one place. For a map $\Lam^v\to N$ surjective on $\mathcal H^0$, lift its columns to the degree-zero term. Their residues span this term, so a basis change gives the identity and redundant zero columns. This proves the fibre formula and the assertions about iteration.

For the inclusion assertion, its first projection becomes an isomorphism after derived reduction. It is therefore invertible, and a triangular automorphism of the target restores the standard inclusion. Pushing out a triangle along this map adds precisely the indicated free summand to its middle term.

Derived reduction annihilates $\fm\Hom(F,K[1])$. Connecting morphisms with the stated residues consequently have isomorphic reduced fibres. The minimal model of the new fibre has one nonzero term, in degree zero, of the same rank as the original fibre. It is therefore free in degree zero.
\end{proof}

Let $W'\subset Y$ be open, and let $y=y_0,y_1,\ldots,y_{c-1}$ be distinct generic points of $Y\setminus W'$. Choose an affine Cartier complement $U_i$ about each $y_i$ avoiding the other listed points, and write $D_i$ for its boundary. Extend these opens to a finite cover of $Y$ by affine Cartier complements. Choose affine opens $W_j$, $1\le j\le s$, covering $W'$, each principal in a member of this cover and trivializing all the boundary lines. We keep these choices fixed in the next two lemmas and in the construction that follows.

\begin{lemma}\label{derived_projections}
Let $B,T$ be perfect complexes of the same weight which are bundles on $W'$, and write $\widehat B_y=Z\op\Lam^f$. Suppose $t\ge1$ satisfies $tf\ge\mu_\Lam(\mathcal H^0\widehat T_y)$ and that decompositions
\[
 B^{\op t}|_{W_j}\simeq T|_{W_j}\op Q_j,
 \qquad
 (\widehat B_{y_i})^{\op t}\simeq\widehat T_{y_i}\op Q_i
 \quad(i>0)
\]
are given. Put $e=1+(s+c)t$. There is a morphism $\phi\colon C\to T$, where $C$ is a sum of $e$ twists of $B$ by integral powers of the fixed boundary lines, whose last component is zero from an untwisted copy of $B$. Its fibre $K$ contains this copy of $B$ and satisfies
\[
 K|_{W_j}\simeq Q_j\op(B|_{W_j})^{\op(e-t)},\qquad
 \widehat K_{y_i}\simeq Q_i\op(\widehat B_{y_i})^{\op(e-t)}
 \quad(i>0).
\]
At $y$, a source automorphism takes $\widehat\phi_y$ to $(0,p)$, where $p\colon\Lam^{ef}\to\widehat T_y$ is surjective on $\mathcal H^0$. In particular, if $\widehat T_y$ is nonpositive, then
\[
 \widehat K_y\simeq Z^{\op e}\op\Omega(\widehat T_y)
                            \op\Lam^{ef-\mu(\widehat T_y)}.
\]
\end{lemma}
\begin{proof}
In $\mathcal H^0C(B,T)$ consider the image $\JJ$ of the composition map
\[
       \mathcal H^0(B^\vee)\otimes\mathcal H^0(T)
                    \longrightarrow\mathcal H^0 C(B,T),
\]
where the left side is descended from the gerbe. Locally this map composes morphisms through a free rank-one object. In completed Morita coordinates, its image consists of sums of composites through finite free $\Lam$-modules in degree zero. This follows by comparing composition through the bundle $P$ of Lemma~\ref{division} after faithfully flat splitting, as in Lemma~\ref{projection}.

Restriction of $\JJ$ to the designated free part of $\widehat B_y$ surjects onto $(\mathcal H^0\widehat T_y)^f$. Choose a block of $t$ maps on $U_0$ which is surjective from that free part on $\mathcal H^0$, using Lemma~\ref{derived_interpolation}. On each $W_j$, use the given projection and clear denominators in $\JJ$ on the ambient affine. These give a separate block of $t$ maps for each $W_j$.

At $y_i$ for $i>0$, approximate the given projection using the full morphism module on $U_i$, up to a common nonzero residue scalar. Its restriction to the designated target summand is invertible by Lemma~\ref{derived_minimal}. Extend all the blocks by Lemma~\ref{derived_interpolation}, and add the reserved zero component.

For a block extended from an open missing $y$, multiply by a sufficiently high power of its boundary section to make its completed image lie in $\JJ$ at $y$. Indeed $\mathcal H^0C(B,T)/\JJ$ vanishes on $W'$, so its stalk at the generic point $y$ of the complement has finite length. This multiplication preserves the block on its original open. Blocks from opens containing $y$ already lie in $\JJ$ there. The construction applies to global derived morphisms because their restrictions to an affine are sections of $\mathcal H^0C(B,T)$.

At each $W_j$ and $y_i$ with $i>0$, its designated block is a split projection after an automorphism. Eliminate the other columns to obtain the asserted fibres. At $y$, write the map as $(q,p)$ on $Z^{\op e}\op\Lam^{ef}$. Every column of $q$ factors through a finite free module in degree zero, and therefore lifts through $p$, since maps from $\Lam$ compute $\mathcal H^0$. A triangular automorphism gives $(0,p)$. Lemma~\ref{derived_minimal} gives the final formula when the target is nonpositive.
\end{proof}

\begin{lemma}\label{derived_evaluation}
Let $K\to B'\to F\xrightarrow{\delta}K[1]$ be a triangle of perfect complexes. Assume that $K$ is nonpositive near $y$, that $K,F$ are bundles on $W'$, and that $\widehat\delta_{y_i}=0$ for $i>0$. After twisting $K$ by a nonnegative power of $D_0$ and multiplying $\delta$ by a section which is invertible at $y$, one can arrange a surjection
\[
                         A(B')\longrightarrow A(F).
\]
This operation preserves the isomorphism class of $\widehat B'_y$, the vanishing of the connecting morphisms at the other $y_i$, and the bundle property on $W'$. In particular, if $F$ contains a direct summand $B$ with $I(A(B))=\OO_X$, then $I(A(B'))=\OO_X$.
\end{lemma}
\begin{proof}
The coherent sheaf $\mathcal H^1(K\otimes^{\mathbf L}E)$ vanishes near $y$, since $K$ is nonpositive there. Choose a principal open $(U_0)_a$ about $y$ where it vanishes. Extend $a$ to a section of a power of $\OO_Y(D_0)$ and multiply by the canonical boundary section. The resulting section is invertible on $(U_0)_a$ and vanishes on its complement. A sufficiently high power annihilates $\mathcal H^1(K\otimes^{\mathbf L}E)$.

Postcompose $\delta$ with multiplication by this power and take the new fibre. By naturality, the boundary from $\mathcal H^0(F\otimes^{\mathbf L}E)$ to the twisted $\mathcal H^1(K\otimes^{\mathbf L}E)$ vanishes. Exactness of finite pushforward gives the surjection. At $y$ the multiplication is invertible, and at the other $y_i$ it preserves the zero connecting map. On $W'$ the ends are bundles, so the middle remains a bundle. Finally, a local free summand of $A(B)$ lifts through the surjection and splits on neutralizing local charts of $X$.
\end{proof}

\begin{proposition}\label{derived_improve}
Let $H$ be a twisted perfect complex with $I(A(H))=\OO_X$, and let $W'$ be its bundle locus. Suppose $y_0,\ldots,y_{c-1}$ are distinct generic points of $Y\setminus W'$ and that each $\widehat H_{y_i}$ is nonpositive, has positive Euler rank, and contains a free summand in degree zero in its Morita coordinates. There is a twisted perfect complex $H'$ which is a bundle on $W'$ and at $y_0$, satisfies $I(A(H'))=\OO_X$, and is a positive direct power of $H$ on completion at every $y_i$ with $i>0$.
\end{proposition}
\begin{proof}
Use the fixed affine cover and boundary lines above, and write $y=y_0$ and $\widehat H_y=M\op\Lam$. The Euler rank $\rho$ is the alternating sum of free ranks in a local model. Since $\rho(M)+1$ is a positive integer, $\rho(M)\ge0$. We construct perfect complexes $B$ with $I(A(B))=\OO_X$ and
\[
 \widehat B_y=M^{\op a}\op\Lam^f,\qquad f\ge a\ge1,
\]
whose restrictions to each $W_j$ and completions at each $y_i$, $i>0$, are direct powers of $H$ of the same multiplicity $n_B$. Initially $B=H$ and $a=f=n_B=1$.

Choose even $h\ge2$ with $\Omega^hM=0$. Put $p_j=\mu(\Omega^jM)$ and use the integers $t_i$ of \eqref{uniformregular}, with $e_0=1$ and $e_i=1+(s+c)t_i$. Apply Lemma~\ref{derived_projections} to form the paired rows \eqref{rows} as triangles, starting with $K_0=B$ and $L_0=0$. On every $W_j$ and at each $y_i$ with $i>0$, the fibre multiplicities satisfy \eqref{powers}. Each fibre for $i\ge1$ contains the reserved summand $B$.

At $y$, Lemma~\ref{derived_projections} gives, for either target $T$ in step $i$,
\[
            M^{\op ae_i}\op\Omega(\widehat T_y)
                            \op\Lam^{e_i f-\mu(\widehat T_y)}.
\]
Thus the expansions \eqref{expansions} hold with $M_j=\Omega^jM$. Inductively,
\[
 \mu(\widehat T_y)\le
 a\sum_{j=0}^{i-1}e_{i-1-j}p_j+e_{i-1}f\le t_i f.
\]
This verifies the projection bound at every step and keeps the targets nonpositive at $y$. At the protected points the required coordinate projections exist because the preceding multiplicities are at most $e_{i-1}\le t_i$.

At stage $h$, the nonfree terms of the two completed fibres agree. Additivity of Euler rank in the paired triangles and evenness of $h$ give
\[
 \widehat{K_h}_y\simeq\widehat{L_h}_y\op\Lam^b,
 \qquad b=\rho(\widehat B_y)=a\rho(M)+f.
\]
Approximate this split inclusion on $U_0$ and push out the second triangle, using Lemma~\ref{derived_minimal}. Lemma~\ref{derived_interpolation} extends its connecting morphism after twisting $K_h$ by a power of $D_0$. At $y$ the new middle term is $(\widehat B_y)^{\op e_h}\op\Lam^b$.

At the other $y_i$, further powers of the boundary section kill the connecting morphism. Its degree-one morphism sheaf vanishes on $W'$ and has finite length at these generic points of the complement. On each affine $W_j$ the triangle splits because its ends are bundles. Since $h-1\ge1$, the quotient $L_{h-1}$ contains the reserved $B$. Lemma~\ref{derived_evaluation} preserves the evaluation ideal without changing these local descriptions.

We have therefore replaced $B$ by a perfect complex with parameters
\[
 a'=ea,\qquad f'=ef+b,\qquad n_{B'}=(e+1)n_B,
 \qquad e=e_h.
\]
The integer $e$ depends only on the fixed cover and $M$. Consequently \eqref{powerratio} holds with Euler rank in place of rank, and both $f/a$ and $n_B/a$ tend to infinity. No double dual is taken during this construction.

Put $q=1+s+c$ and $g=\widehat H_y$. Choose enough growth steps that $n_B\ge qa$ and
\[
        u=f-a\ge qa\max\{\mu_\Lam(\mathcal H^0g),
                   \mu_{\Lam^\opp}(\mathcal H^0(g^*))\},
\]
where $g^*$ is the derived dual. Set $T=H^{\op qa}$. Lemma~\ref{derived_projections}, with $t=1$, gives maps $\phi\colon C\to T$ and $\psi\colon C'\to T^\vee$ from sums of $q$ twists of $B$ and $B^\vee$. At the protected points and on the $W_j$, use coordinate projections from $n_B$ copies onto $qa$ copies. Define
\[
        K=\operatorname{fib}(\phi),\qquad
        F=\operatorname{Cone}(T\xrightarrow{\psi^\vee}(C')^\vee).
\]

Derived biduality identifies the reserved summand of $F$ with $B$. On every $W_j$ and at each protected point, $K$ and $F$ are powers of $H$ of multiplicity $qn_B-qa$. At $y$, put $N=g^{\op qa}$ and $z=qu$. After elimination the two completed maps are $(0,p_1)$ and $(0,p_2)$, where
\[
     p_1\colon\Lam^z\to N,\qquad
     p_2\colon(\Lam^\opp)^z\to N^*,
\]
are surjective on degree-zero cohomology. Hence
\[
 \widehat K_y\simeq N\op\operatorname{fib}(p_1),\qquad
 \widehat F_y\simeq N\op\operatorname{Cone}(p_2^*).
\]
In particular, $K$ is nonpositive near $y$. Adding the triangles of $p_1$ and $p_2^*$, as in \eqref{complement}, gives
\[
        \widehat K_y\longrightarrow\Lam^{2z}
             \longrightarrow\widehat F_y\longrightarrow\widehat K_y[1].
\]

Approximate and globalize this connecting morphism by Lemmas~\ref{derived_interpolation} and~\ref{derived_minimal}. Its fibre is free at $y$. Kill its completed classes at the remaining $y_i$ by boundary powers, and apply Lemma~\ref{derived_evaluation}. The resulting fibre $H'$ is a bundle on $W'$ and at $y$, has unit evaluation ideal after applying $A$, and is a positive direct power of $H$ at the other listed points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{modulecover}]
Choose a reflexive twisted sheaf $G_X$ with $I(G_X)=\OO_X$. For an algebraic space, Lemma~\ref{start} supplies it. For a stack, choose a twisted sheaf $J_0$ with unit evaluation ideal on the pullback gerbe over $Y$, and put $G_X=(p_*(J_0\otimes E))^{\vee\vee}$. On a neutralizing strictly henselian local chart of $X$, the finite algebra is a product of local rings. The restriction of $J_0$ to each factor has a free summand. Thus its tensor product with $E$, after pushforward, contains $p_*E$ as a summand, which survives double dualization.

Set $H=\mathbf Lp^*G_X$. This complex is perfect because $G_X$ is perfect on regular charts, and it is nonpositive. The projection formula gives
\[
                    A(H)=G_X\otimes p_*E.
\]
Thus $I(A(H))=\OO_X$. Pulling back a local free summand of $G_X$ shows that $H$ has a bundle summand on neutralizing local charts and has positive Euler rank everywhere.

This summand gives a copy of $\Lam$ in the completed Morita coordinates at every point of $Y$. Indeed, the composition ideal in $\End(P)$ of derived morphisms through the completed complex is the unit ideal. This follows after faithfully flat neutralization from the pulled-back free summand; the morphism modules and their composition images commute with flat base change. Since $\Delta$ is a division ring, one composite is a unit and splits off $P$.

Let $W$ be the bundle locus of $G_X$. If its complement is nonempty, choose $x$ generic in a component of $X\setminus W$. Such a point exists also for the stack: the finite surjection is closed, so one can take the image of an irreducible component upstairs. The points of $Y$ over $x$ form a finite set of generic points of $p^{-1}(X\setminus W)$.

For the last assertion in the stack case, both projections of $Y\times_XY$ to $Y$ are finite. The orbit of a point is finite and consists of the points with the same image. It contains no strict specialization $y\leadsto y'$. Otherwise lift this specialization along the first projection, starting at an arrow from $y$ to $y'$, by closedness on the closure of the arrow. The second projection gives a further strict specialization in the orbit, by incomparability for finite maps. Iteration contradicts finiteness. Any generization in $p^{-1}(X\setminus W)$ must still lie over $x$, proving the assertion.

The bundle locus of a perfect complex is open, as follows by eliminating invertible entries in local free models. Apply Proposition~\ref{derived_improve} successively to the points over $x$ at which $H$ is not a bundle. At each step, the untreated completions remain positive direct powers of their original complexes. They therefore remain nonpositive, of positive Euler rank and with a free summand. After finitely many steps, $H$ is a bundle on a neighbourhood of $p^{-1}(W\cup\{x\})$ and $I(A(H))=\OO_X$.

Finiteness of $p$ permits shrinking the base so that $H$ is a bundle over the inverse image of a neighbourhood of $W\cup\{x\}$. On an affine neutralizing chart, this bundle is a direct summand of a finite free module over the finite algebra. Tensoring with $E$ and pushing forward gives a direct summand of a sum of copies of $p_*E$. Thus $A(H)$ is locally free on $W$ and at $x$, with positive rank by its evaluation ideal. Replace $G_X$ by $A(H)^{\vee\vee}$. Its bundle locus has strictly increased, and its evaluation ideal remains the unit ideal. Noetherian induction proves the theorem.
\end{proof}

\subsection{Proper algebraic spaces}\label{spaces}

A reflexive sheaf on a regular algebraic space is locally free at points of codimension at most two. On a smooth proper threefold its nonfree locus is therefore finite. We use a projective modification to globalize extension classes at these points.

\begin{theorem}\label{properthree}
Every class in $H^2_{\et}(X,\GG)$ has an Azumaya representative if $X$ is a smooth proper algebraic space of dimension at most three over a field.
\end{theorem}

\begin{lemma}\label{space_vanishing}
Let $X$ be a smooth proper integral algebraic space of dimension three over an algebraically closed field. There is a line bundle $L$ on $X$ such that, for every reflexive coherent sheaf $T$ on $X$,
\begin{equation}\label{h2}
                 H^2(X,T\otimes L^m)=0\quad(m\gg_T0).
\end{equation}
\end{lemma}
\begin{proof}
By Chow's lemma, there is a proper birational morphism $h\colon Y\to X$ from a projective integral scheme. Let $D$ be the image of the locus where $h$ is not quasi-finite. Positive-dimensional fibres over a divisor would give a proper closed subset of $Y$ of dimension at least three. Hence $\dim D\le1$. The restriction of $h$ over $X\setminus D$ is finite and birational, and normality of $X$ makes it an isomorphism.

Choose a very ample line bundle $A$ on $Y$. Its restriction over $X\setminus D$ extends to a line bundle $L$ on $X$: take the reflexive extension on regular \'etale charts, where rank-one reflexive modules are invertible, and use uniqueness to descend.

The line bundle $A$ is also $h$-ample, by the graph embedding. Relative and absolute Serre vanishing, together with Leray, give
\[
 H^i(X,P_m)=0\quad(i>0,\ m\gg_T0),
 \qquad P_m=h_*(h^*T\otimes A^m).
\]
The identification over $X\setminus D$ extends to a morphism $P_m\to T\otimes L^m$ because the target is reflexive.

The kernel and cokernel of this morphism are supported on $D$ and have no cohomology in degrees greater than one. Indeed, filter by powers of the ideal of the reduced support and compare each quotient with its pullback to the finite normalization. The normalized proper curves are schemes, and the comparison has kernel and cokernel supported at finitely many points. Applying the two exact sequences associated with the image of $P_m\to T\otimes L^m$ gives \eqref{h2}.
\end{proof}

\begin{lemma}\label{space_extensions}
Let $X,L$ be as in Lemma~\ref{space_vanishing}, let $\G\to X$ be a banded $\GG$-gerbe, and let $S\subset X$ be a finite set of closed points. Suppose $F,B$ are coherent twisted sheaves of the same weight, $F$ is locally free on $X\setminus S$, and $B$ is reflexive. For all sufficiently large $m$, any collection of completed local extension classes of $F$ by $B$ at the points of $S$ is induced by an extension of $F$ by $B\otimes L^m$ on $\G$, after choosing local trivializations of $L$.
\end{lemma}
\begin{proof}
Let $M_i$ be the ordinary coherent sheaf on $X$ obtained by descending $\EE^i(F,B)$. The local-to-global Ext sequence contains
\[
 \Ext^1_{\G}(F,B\otimes L^m)\longrightarrow
 H^0(X,M_1\otimes L^m)\longrightarrow H^2(X,M_0\otimes L^m).
\]
The derived Hom complex has weight zero. On neutralizing charts it is the ordinary derived Hom complex, and invariants of the band are exact. Thus the displayed sequence is the usual five-term sequence.

The sheaf $M_0$ is reflexive by the kernel and depth argument in Lemma~\ref{transport}. Lemma~\ref{space_vanishing} therefore kills the last group for $m$ sufficiently large. Since $F$ is locally free off $S$, the sheaf $M_1$ is supported on $S$. Flat base change for Ext identifies its sections with the completed local extension groups. Completion preserves these finite-length modules, so the first map realizes every prescribed collection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{properthree}]
Over an algebraically closed field we may work on a connected component. In dimension at most two the reflexive sheaf of Lemma~\ref{start} is already locally free. Assume $\dim X=3$, and let $G$ be the reflexive starting sheaf of rank $r$. Write $S$ for its finite nonfree locus and choose $L$ as in Lemma~\ref{space_vanishing}.

For each $x\in S$, choose a completed \'etale chart with regular local ring $R$ and a neutralization of the gerbe. Both $\xloc G$ and its dual have projective dimension at most one. Choose a presentation
\[
 0\longrightarrow R^{b_x}\longrightarrow R^{b_x+r}
       \longrightarrow\xloc G\longrightarrow0.
\]
Since $I(G)=\OO_X$, there is an integer $N$ such that $M=(\xloc G)^{\op N}$ contains $R^{b_x}$ at every point of $S$.

Starting with $B_0=G^{\op N}$, we construct reflexive twisted sheaves $B_s$ that are locally free off $S$ and satisfy
\[
                  \xindexed{B_s}=M\op R^{sr}\qquad(x\in S).
\]
Suppose $B_s$ has been constructed and write $\xindexed{B_s}=R^{b_x}\op P$. Add $P$ to the kernel and middle term of the preceding presentation, using the identity on $P$. The resulting local extension of $\xloc G$ by $\xindexed{B_s}$ has middle module $\xindexed{B_s}\op R^r$.

Lemma~\ref{space_extensions} realizes these extensions simultaneously, with kernel a twist of $B_s$ by $L^m$. Let $B_{s+1}$ be the middle term. It is locally free off $S$ because the extension has locally free ends there. At each point of $S$ it has the required completed module, which is reflexive. This proves the induction.

Set $u=Nr$. At each point choose presentations of $M$ and $M^*$, and dualize the second:
\[
 0\to R^b\to R^{b+u}\to M\to0,\qquad
 0\to M\to R^{a+u}\to R^a\to Q\to0.
\]
Here $Q=\Ext^1_R(M^*,R)$ has finite length. Put $J=\ker(R^a\to Q)$ and choose $s$ so that $t=sr\ge\max(a,b)$ at every point of $S$.

Let $B=B_s$. The local maps
\[
          \xloc B=M\op R^t\longrightarrow R^a\longrightarrow Q
\]
define a finite-length quotient of $B$ on $\G$. Indeed, they factor through finite infinitesimal neighbourhoods of the points of $S$, where completion makes no change. Let $F$ be its kernel. Then
\[
                    \xloc F=M\op J\op R^{t-a}.
\]
In particular $F$ is locally free off $S$.

Add the two short exact sequences with quotients $M$ and $J$, the identity onto $R^{t-a}$, and the identity from $R^{t-b}$ in the kernel. This gives
\[
             0\to \xloc B\to R^{2(u+t)}\to\xloc F\to0 .
\]
Apply Lemma~\ref{space_extensions} once more. The resulting extension of $F$ by a twist of $B$ has free middle term at every point of $S$ and is locally free elsewhere. It is the required positive-rank twisted vector bundle.

For an arbitrary ground field, apply the construction over its algebraic closure. The twisted bundle and its weight condition descend to a finite subextension by finite presentation: descend the presentation matrices, descent isomorphisms and their identities on a finite affine atlas and its quasi-compact overlaps. Local freeness and positive rank descend faithfully flatly. Finite locally free descent in \S\ref{twisted_descent} then proves the assertion over the original field.
\end{proof}

\subsection{Tame Deligne--Mumford stacks}\label{dmextension}

We use the local quotient structure of \cite{AOV,AOVcorr} to carry out the paired-kernel construction with the stabilizer action.

\begin{theorem}\label{dmtheorem}
Let $\mathcal X$ be a smooth separated Deligne--Mumford stack of finite type over a field, with scheme coarse moduli space $S$. Assume that the geometric stabilizer orders are invertible in the field. Then
\[
             \Br(\mathcal X)=\Brp(\mathcal X)=H^2_{\et}(\mathcal X,\GG).
\]
The generic stabilizer may be nontrivial. In characteristic zero the order hypothesis is automatic.
\end{theorem}

Until the proof of the theorem, assume that the field $k$ is algebraically closed and that $\mathcal X$ is connected. Fix a $\GG$-gerbe $\mathcal P\to\mathcal X$, and write $p\colon\mathcal P\to S$ for the composite. For an open $U\subset S$, write $\mathcal P_U=p^{-1}(U)$.

\begin{lemma}\label{eqv_local}
The scheme $S$ is normal and separated of finite type over $k$. For a closed point $x\in S$, put $A=\widehat{\OO}_{S,x}$. There are a complete regular local $k$-algebra $R$ with residue field $k$, a finite group $H$ acting on $R$, and a central extension
\[
  A=R^H,\qquad \mathcal X_A\simeq[\Spec R/H],\qquad
  1\longrightarrow\mu_n(k)\longrightarrow\Gamma
       \longrightarrow H\longrightarrow1,\qquad n=|H|,
\]
such that $|\Gamma|$ is invertible in $k$. The category of coherent weight-one sheaves on $\mathcal P_A$ is equivalent to the category of finite semilinear $\Gamma$-modules over $R$ on which $\mu_n(k)$ acts by a fixed faithful character $\chi$.

Write $\mathbf F(V)=R\otimes_k V$ with its diagonal action and set $T_x=\operatorname{Ind}_{\mu_n(k)}^\Gamma\chi$. There is a reflexive twisted sheaf $G_0$ whose completed module contains $\mathbf F(T_x)$ as a direct summand for every closed point $x\in S$.
\end{lemma}
\begin{proof}
By Keel--Mori \cite[Theorem~1.1 and Corollary~1.3]{KM}, $S$ is separated of finite type. The tame quotient theorem \cite[Theorem~3.2, Corollary~3.3 and the proof of Proposition~3.6]{AOV} gives, \'etale locally on $S$, a presentation of $\mathcal X$ as the quotient of a finite scheme over the chart by a finite group of invertible order. The covering scheme is \'etale over $\mathcal X$, so it is regular. Its invariant ring is normal. The coarse map is a homeomorphism on underlying spaces and has exact direct image on quasi-coherent sheaves.

Lift $\Spec A$ to such a chart and decompose its finite algebra into complete local factors. The factors form one orbit because the invariant ring is local. A factor and its stabilizer give $[\Spec R/H]$, with $A=R^H$. The ring $R$ is the completion of a local ring of the \'etale atlas: the extended maximal ideal of $A$ is primary to its maximal ideal. Hence $R$ is regular and has residue field $k$.

The gerbe has an object over $\Spec R$ because $R$ is strictly henselian. Since $\Pic(R)=0$, choose an isomorphism between this object and each of its translates by $H$. The defect of composition is a cocycle in $Z^2(H,R^\times)$. Its class is killed by $n$ by restriction and corestriction. Hensel's lemma makes the $n$-th power map on $R^\times$ surjective, with kernel $\mu_n(k)$. The corresponding cohomology sequence therefore permits a cocycle with values in $\mu_n(k)$. Choose its sign according to the weight convention. It defines the stated central extension, and descent identifies twisted sheaves with the indicated semilinear modules.

To construct $G_0$, choose a surjective \'etale atlas $U\to\mathcal X$ from a finite disjoint union of affine schemes neutralizing $\mathcal P$. This map is representable, quasi-finite and separated. Indeed its relative diagonal is a section of the separated isomorphism space over the closed absolute diagonal of $U$. The representable Zariski main theorem \cite[Theorem~8.6(ii)]{Rydh} gives a factorization $U\hookrightarrow Y\to\mathcal X$ with the second map finite. Extend a twisted line from $U$ to the gerbe over $Y$, push it forward to $\mathcal P$, and take the double dual.

After pullback to $\Spec R$, choose a local factor whose closed point lies in $U$. This factor lies entirely in $U$, so it is finite \'etale over the strictly henselian ring $R$ and is a copy of $\Spec R$. Its point has a free $H$-orbit because $U$ has trivial stabilizers. The sum of the translated line summands is $\mathbf F(T_x)$: the stabilizer in $\Gamma$ of the chosen factor is the central subgroup, acting by $\chi$. This direct summand survives double dualization.
\end{proof}

We write $\xloc F$ for the module of a sheaf $F$ in these coordinates, and $\fm_R,\fm_A$ for the maximal ideals of $R,A$. The representation $T_x$ contains every irreducible representation of central weight one. If $V$ has central weight zero, the tensor identity gives $T_x\otimes V\simeq T_x^{\op\dim V}$. The local summand condition in Lemma~\ref{eqv_local} is preserved by tensoring with a vector bundle of weight zero and positive rank. It also passes from the quotient of an extension to its middle term: a lift from $\mathbf F(T_x)$ can be averaged to an equivariant lift.

\begin{lemma}\label{eqv_interpolation}
Every nonempty affine open $U\subset S$ is the complement of the support of an effective Cartier divisor $D$. For coherent sheaves $F,H$ of the same weight on $\mathcal P_U$, Hom and Yoneda $\Ext^1$ are finite $\Gamma(U,\OO_U)$-modules and commute with flat base change to Noetherian affines. An extension with locally free quotient splits. At a closed point $x\in U$, their completions are
\[
       \Ext^i_R(\xloc F,\xloc H)^\Gamma\qquad(i=0,1).
\]

If $F,H$ are defined on $\mathcal P$, an extension of $F|_{\mathcal P_U}$ by $H|_{\mathcal P_U}$ extends to an extension of $F$ by $H\otimes p^*\OO_S(mD)$ for some $m\ge0$. Lemmas~\ref{swap} and~\ref{tor} hold with these boundary twists and with equivariant free complements $\mathbf F(V)$.
\end{lemma}
\begin{proof}
Take the reduced inverse images on $\mathcal X$ of the divisorial components of $S\setminus U$. Their sum is an effective Cartier divisor by regularity on the finite quotient charts. Codimensions agree on these charts by finiteness. The stabilizer orders are bounded on a finite collection of charts, so a positive power of its line bundle has trivial stabilizer action on every fibre.

This power descends to $S$. To check descent on a quotient chart, choose an invariant nonzero section on a closed orbit, lift its values on the affine covering scheme, and average. The section trivializes the line over the inverse image of an open neighbourhood of the orbit. Thus pullback of the invariant direct image recovers the line bundle. Its canonical section also descends and defines an effective Cartier divisor $D$ on $S$. The possible remainder of $S\setminus U$ outside $\supp D$ has codimension at least two. Since $S$ is normal and separated and $U$ is affine, Remark~\ref{double} excludes this remainder.

The sheaves $p_*\EE^i_{\mathcal P}(F,H)$ are coherent and commute with flat base change. Indeed the equal-weight Ext sheaves descend through the $\GG$-gerbe, and finite quotient charts compute their further direct images by invariants. Resolutions with finite terms give the base-change assertion. Taking weight zero and taking tame invariants are exact, so both steps have zero higher direct images on quasi-coherent sheaves. The local-to-global Ext sequence over $U$ now gives the assertions about Hom, extensions, and their completions.

The proof of Lemma~\ref{globalize} with $U=V$ applies after pulling back $D$. The open immersion is affine, and localization by its section and coherent approximation give the required global extension.

For Lemma~\ref{swap}, approximate the equivariant split inclusion modulo $\fm_A$ in the Hom module. Its first projection is invertible by Nakayama, since $\fm_A R\subset\fm_R$. Make the pushout on a principal neighbourhood of $x$ and clear its denominator in $\Ext^1$ as in that lemma. The resulting scalar is a unit at $x$.

For Lemma~\ref{tor}, match the equivariant extension class modulo $\fm_A$. After forgetting the action, the classes agree modulo $\fm_R\Ext^1_R(\xloc F,\xloc H)$. The Tor calculation in that lemma proves that the new middle module is free over $R$.
\end{proof}

For a finite semilinear $\Gamma$-module $N$ over $R$, put
\[
       \overline N=N/\fm_RN,\qquad
       \epsilon(N)=\sum_{i\ge0}(-1)^i
                      [\Tor_i^R(N,k)]\in R_k(\Gamma),
\]
where $R_k(\Gamma)$ is the representation ring. The sum is finite by regularity and is additive in exact sequences. An equivariant $k$-linear lift of $\overline N$ into $N$ gives a minimal free cover $\mathbf F(\overline N)\to N$. Such a lift exists by averaging. These covers are unique up to equivariant isomorphism by lifting between them and reducing modulo $\fm_R$. Their kernels, denoted by $\Omega N$, respect direct sums, vanish on free modules, and satisfy $\Omega^hN=0$ for $h>\dim R$. In particular $\epsilon(\mathbf F(V))=[V]$.

\begin{lemma}\label{eqv_euler}
Let $G_0$ be a reflexive twisted sheaf satisfying the local summand condition of Lemma~\ref{eqv_local}, and let $x$ be a closed point outside its bundle locus. There are a vector bundle $Q$ of weight zero, an integer $L\ge1$, and a representation $D$ containing $T_x$ such that $G=(G_0\otimes Q)^{\op L}$ has the same bundle locus, satisfies the same local summand condition, and has a decomposition
\[
       \xloc G=M\op\mathbf F(D),\qquad
       \epsilon(M)=(L-1)[D],\qquad d=\dim_kD>0.
\]
\end{lemma}
\begin{proof}
Let $K\subset\Gamma$ be the kernel of the tangent representation at $x$. An equivariant lift of $\fm_R/\fm_R^2$ gives parameters identifying $R$ with a power series ring, so $K$ acts trivially on $R$. Decompose $\xindexed{G_0}$ into its $K$-isotypic parts. In $\epsilon(\xindexed{G_0})|_K$, the multiplicity of each irreducible is the ordinary $R$-rank of its multiplicity module. These ranks are nonnegative. The restriction is therefore an actual representation containing $T_x|_K$.

Let $\mathcal V$ be the pullback to $\mathcal P$ of $\OO_{\mathcal X}\op T_{\mathcal X/k}$, of rank $r$. Choose $c\ge2$ divisible by $|\Gamma|$ and set
\[
       Q=\mathbb S_{(c-1)(r-1,r-2,\ldots,0)}(\mathcal V).
\]
Here $\mathbb S_\lambda$ is the integral Schur module functor, with its semistandard tableau basis. It is free on free modules, commutes with base change, and has diagonal character given by the Schur polynomial \cite{Fulton}. The bundle $Q$ has central weight zero at every point.

In positive characteristic, lift representations of $\Gamma$ to free lattices over the Witt vectors of $k$. Such lifts exist because every representation is a summand of a finite sum of regular modules and the defining idempotent lifts by completeness. Averaging makes each module of intertwining maps a direct summand of the ordinary Hom module. Its rank is the dimension of its reduction. Hence distinct irreducibles lift to distinct absolutely irreducible representations, and lifted characters determine the original multiplicities. The eigenvalues lift as roots of unity of order prime to the characteristic. The integral construction of $\mathbb S_\lambda$ gives the same character after lifting.

For eigenvalues $z_1,\ldots,z_r$, the alternant formula gives
\[
          \operatorname{char}_{Q(x)}(z_1,\ldots,z_r)
                 =\prod_{i<j}\frac{z_i^c-z_j^c}{z_i-z_j},
\]
where each factor is evaluated as a polynomial. An element outside $K$ has two unequal eigenvalues on $\mathcal V_x$, since the trivial summand supplies the eigenvalue one. All eigenvalues are $c$-th roots of unity. Thus the character vanishes outside $K$. Since $K$ acts trivially, $Q(x)$ is a positive integral multiple of the inflated regular representation of $\Gamma/K$; the multiple equals the multiplicity of the trivial character of the quotient.

Tensoring an Euler class with $k[\Gamma/K]$ is induction of its restriction to $K$. Consequently
\[
                 \epsilon(\xindexed{G_0\otimes Q})=[D]
\]
for an actual weight-one representation $D$ containing $T_x$. The last assertion follows from the summand $T_x|_K$ and induction--restriction. Also $\xloc Q\simeq\mathbf F(Q(x))$ by an equivariant minimal free cover.

Choose $L$ large enough that $\mathbf F(D)$ is a summand of $(\xindexed{G_0\otimes Q})^{\op L}$. This is possible because $T_x$ contains every irreducible of central weight one. Tensoring by $Q$ retains the required summand at every other point by the tensor identity following Lemma~\ref{eqv_local}. It preserves the bundle locus because $Q$ has positive rank. Additivity of $\epsilon$ gives the stated formula for $M$.
\end{proof}

Fix $G,M,D,L$ as in Lemma~\ref{eqv_euler}, and let $W$ be the bundle locus of $G$. Choose affine opens $U_i$ with Cartier boundaries $D_i$ covering $S$, with $x\in U_1$. As in \S\ref{generalfinish}, choose finitely many opens $W_1,\ldots,W_s$ covering $W$, each principal in some $U_i$ and trivializing all $\OO_S(D_i)$. Restrictions of sheaves below mean their restrictions to the inverse images on $\mathcal P$.

\begin{lemma}\label{eqv_projection}
Let $B,T$ be reflexive twisted sheaves of the same weight, locally free on $W$, and write $\xloc B=Z\op\mathbf F(D^{\op f})$. Suppose $t\ge1$ satisfies $tf\ge\dim_k\overline{\xloc T}$ and that on every $W_j$ there is a decomposition $B^{\op t}|_{W_j}\simeq T|_{W_j}\op Q_j$. Put $e'=1+(s+1)t$. There is a map from a sum $C$ of $e'$ twists of $B$ by powers of the fixed boundary lines to $T$, surjective on $W$ and at $x$, whose last component is zero on an untwisted copy of $B$. Its kernel $K'$ is reflexive and satisfies
\[
 \begin{aligned}
 K'|_{W_j}&\simeq Q_j\op(B|_{W_j})^{\op(e'-t)},\\
 \xindexed{K'}&\simeq Z^{\op e'}\op\Omega(\xloc T)\op\mathbf F(V),
                       \qquad \dim_kV\le e'fd.
 \end{aligned}
\]
An equivariant automorphism of the completed source makes the map zero on $Z^{\op e'}$ and surjective from $\mathbf F(D^{\op e'f})$. For inverse weight replace $D$ by $D^*$.
\end{lemma}
\begin{proof}
Use the image sheaf of $B^\vee\otimes T\to\HH(B,T)$ on $\mathcal P$ and push it to $S$. By exactness of invariants, its completion consists of equivariant maps which factor through finite free modules after forgetting the action. Restriction to equivariant maps from $\mathbf F(D^{\op f})$ is surjective, by extending such a map by zero on $Z$.

Since $D$ contains every irreducible representation of central weight one, the bound on $tf$ gives a surjection $D^{\op tf}\to\overline{\xloc T}$. Lift equivariantly and approximate the resulting $t$ maps by sections on $U_1$ modulo $\fm_A$. They still surject from the designated free part. The construction of Lemma~\ref{projection}, using Lemma~\ref{eqv_interpolation}, extends this block and one projection block for each $W_j$. Add the reserved zero column. Its restriction to $W_j$ gives the asserted kernel there.

The completed map from $Z^{\op e'}$ lifts through the surjection from the free part. First use its factorization through an ordinary free module, then average the lift. Triangular elimination makes this component zero. Split the residue surjection of the remaining free cover as a map of representations, lift the decomposition by $\mathbf F$, and eliminate its redundant columns equivariantly. The remaining cover is minimal, giving the formula for $\xindexed{K'}$ and the bound on $\dim V$. Reflexivity follows from the depth argument in Lemma~\ref{projection} on regular charts.
\end{proof}

\begin{proposition}\label{eqv_growth}
There is an integer $e>0$ such that for every $v\ge0$ there is a reflexive twisted sheaf $B_v$, satisfying the local summand condition of Lemma~\ref{eqv_local}, with
\[
 \begin{gathered}
  \xindexed{B_v}\simeq M^{\op a_v}\op\mathbf F(D^{\op f_v}),
  \qquad B_v|_{W_j}\simeq(G|_{W_j})^{\op n_v},\\
  a_v=e^v,\qquad n_v=(e+1)^v,\qquad
  \frac{f_v}{a_v}=L(1+1/e)^v-(L-1).
 \end{gathered}
\]
In particular $f_v\ge a_v$, and both $n_v/a_v$ and $f_v/a_v$ tend to infinity.
\end{proposition}
\begin{proof}
Start with $B=G$ and $a=f=n_B=1$. Suppose that
\[
 \xloc B=M^{\op a}\op\mathbf F(D^{\op f}),\qquad f\ge a\ge1,
 \qquad B|_{W_j}\simeq(G|_{W_j})^{\op n_B}.
\]
Choose even $h>\dim R$, with $h\ge2$, and put $M_j=\Omega^jM$, $p_j=\dim_k\overline{M_j}$ and $e_0=1$. Define
\[
     t_i=1+d e_{i-1}+\sum_{j=0}^{i-1}e_{i-1-j}p_j,
     \qquad e_i=1+(s+1)t_i\qquad(1\le i\le h).
\]
These numbers are independent of $a,f,n_B$.

Apply Lemma~\ref{eqv_projection} to form the two rows \eqref{rows}, starting with $K_0=B$ and $L_0=0$. Their restrictions to every $W_j$ have the multiplicities \eqref{powers}. At stage $i$, their completed kernels have the common summand $\bigoplus_{j=0}^{i-1}M_j^{\op a e_{i-j}}$, an additional summand $M_i^{\op a}$ only for $K_i$, and respective free terms $\mathbf F(V_i)$ and $\mathbf F(V'_i)$ of ranks at most $e_i f d$.

Indeed, syzygies remove the preceding free terms. The residue dimension of either preceding target is at most
\[
       a\sum_{j=0}^{i-1}e_{i-1-j}p_j+e_{i-1}fd\le t_i f,
\]
including at $i=1$. Also the preceding multiplicities on $W_j$ are at most $e_{i-1}\le t_i$. Thus the two requirements of Lemma~\ref{eqv_projection} and the displayed decompositions follow simultaneously by induction.

Since $M_h=0$, the two completed kernels at stage $h$ differ only in their free terms. The source modules of the two rows agree after completion because the twisting lines come from $S$. Additivity of $\epsilon$ and even parity give
\[
 [V_h]-[V'_h]
  =\epsilon(\xindexed{K_h})-\epsilon(\xindexed{L_h})
  =\epsilon(\xloc B)=b[D],\qquad b=a(L-1)+f.
\]
Semisimplicity gives $V_h\simeq V'_h\op D^{\op b}$. Apply the equivariant form of Lemma~\ref{swap} from Lemma~\ref{eqv_interpolation} to obtain the extension \eqref{growthseq}, with completed middle module
\[
          (\xloc B)^{\op e_h}\op\mathbf F(D^{\op b}).
\]

The quotient $L_{h-1}$ contains the reserved $B$, so the middle term retains the local summand condition at every closed point. On each $W_j$ the twist is trivial and the extension splits by Lemma~\ref{eqv_interpolation}. Equation~\eqref{powers} gives $e_h+1$ copies of $B$ there. Taking the double dual preserves these descriptions and the completed module at $x$.

We have therefore replaced $a,f,n_B$ by $ea,ef+b,(e+1)n_B$, where $e=e_h$. Iterating this recurrence proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dmtheorem}]
A twisted vector bundle constructed over an algebraic closure descends to a finite extension of the ground field by finite presentation, as in Theorem~\ref{properthree}. Finite locally free descent in \S\ref{twisted_descent} then gives a bundle over the original field. Formation of the tame coarse space commutes with base change. We may therefore assume that $k$ is algebraically closed and work on one connected component.

Choose $G_0$ by Lemma~\ref{eqv_local}. If its nonfree locus is nonempty, choose a closed point $x$ in it. Apply Lemma~\ref{eqv_euler} and Proposition~\ref{eqv_growth}. Write $B=B_v$, $a=a_v$, $f=f_v$, $n_B=n_v$, and set $q=s+2$, $g=\xloc G$, $g^*=\Hom_R(g,R)$. Choose $v$ such that
\[
       n_B\ge qa,\qquad
       u=f-a\ge qa\max\{\dim_k\overline g,
                              \dim_k\overline{g^*}\}.
\]
Thus $\xloc B=g^{\op a}\op\mathbf F(D^{\op u})$.

Apply Lemma~\ref{eqv_projection} with $t=1$ to the targets $G^{\op qa}$ and $(G^{\op qa})^\vee$, using $B$ and $B^\vee$ as sources. The required projections on $W_j$ exist by $n_B\ge qa$. With $N=g^{\op qa}$ and $P=\mathbf F(D^{\op qu})$, the completed maps become
\[
             N\op P\xrightarrow{(0,p_1)}N,\qquad
             N^*\op P^*\xrightarrow{(0,p_2)}N^*,
\]
where $p_1,p_2$ are surjective. Let $K'$ be the global kernel of the first map and $F$ the global cokernel of the dual of the second. Both are bundles on $W$, and $K'$ is reflexive. The reserved zero column gives a direct summand $B$ in $F$.

Since $N$ is reflexive, the two equivariant sequences \eqref{complement}, with free module $P$, give
\[
            0\longrightarrow\xindexed{K'}\longrightarrow
                  P\op P\longrightarrow\xloc F\longrightarrow0.
\]
Lemma~\ref{eqv_interpolation} and the freeness criterion of Lemma~\ref{tor} give a global extension whose middle term is free at $x$ and locally free on $W$. Its quotient contains $B$, so its reflexive hull retains the local summand condition at every closed point. It has positive rank $2qud$, and its bundle locus strictly contains $W$.

Noetherian induction on $S$ produces a twisted vector bundle of positive rank. Its weight-zero endomorphism algebra descends from $\mathcal P$ to $\mathcal X$ and represents the original class.
\end{proof}

\subsection{Torus gerbes}\label{torusgerbes}

For a torus gerbe, the low-degree Leray terms relate its Brauer classes to those of the base. Shin computes the cohomological Brauer group of a torsion $\GG$-gerbe over an arbitrary scheme \cite[Theorem~1.2]{Shin}. Over a regular base, the following calculation applies to the full second cohomology group and to split tori of arbitrary rank.

\begin{lemma}\label{torus_leray}
Let $S$ be a regular Noetherian scheme and let $\tau\colon\mathcal T\to S$ be a gerbe banded by $T=\GG^r$. On the \'etale site of $S$, with fppf cohomology on the gerbe, we have
\[
 \tau_*\GG=\GG,\qquad R^1\tau_*\GG=\underline{\mathbf Z}^{\,r},
 \qquad R^2\tau_*\GG=0.
\]
Moreover, pullback gives a surjection
\[
       H^2_{\et}(S,\GG)\longrightarrow
       H^2_{\mathrm{fppf}}(\mathcal T,\GG).
\]
\end{lemma}
\begin{proof}
The gerbe is \'etale locally neutral. Functions and characters of line bundles on $BT$ give the first two direct images. The banding identifies the character lattice with the constant sheaf $\underline{\mathbf Z}^{\,r}$.

To compute the third direct image, work over a strictly henselian regular local ring $A$ and use the trivial-torsor atlas of $BT_A$. In total degree two, the base term $H^2(A,\GG)$ vanishes by strict henselianity and smooth-group comparison. Also $\Pic(T_A)=0$, since a Laurent polynomial ring over $A$ is factorial.

A unit on $T_A\times_A T_A$ is a constant times a Laurent monomial. If it is a normalized two-cocycle, both restrictions at the identity are one, so the unit is one. These are all the terms in total degree two. Torsors, line bundles and units on the nerve commute with passage to the strict henselization, and the gerbe is neutral on an \'etale neighbourhood of each point. Thus the computation gives $R^2\tau_*\GG=0$.

On a normal integral component of $S$, the constant sheaf $\mathbf Z$ is the direct image of the constant sheaf of the generic point. This can be checked on connected \'etale charts. Leray therefore injects $H^1_{\et}(S,\mathbf Z)$ into the corresponding group of the function field. The latter is zero: a continuous homomorphism from a profinite group to the discrete group $\mathbf Z$ has finite image. Hence $H^1_{\et}(S,\mathbf Z)=0$ on every component. The asserted surjection now follows from Leray for $\tau$.
\end{proof}

\begin{proposition}\label{torus}
Let $S$ be a regular Noetherian scheme and let $\tau\colon\mathcal T\to S$ be a gerbe banded by a torus that splits after a finite \'etale surjective base change. Then every class in $H^2_{\mathrm{fppf}}(\mathcal T,\GG)$ is represented.
\end{proposition}
\begin{proof}
By finite locally free descent in \S\ref{twisted_descent}, we may pass to a finite \'etale cover of $S$ on which the torus is split. Lemma~\ref{torus_leray} then expresses every class on $\mathcal T$ as the pullback of a class on the base. Apply Theorem~\ref{regular} and pull back its Azumaya representative.
\end{proof}

\begin{corollary}\label{torus_cyclic}
Let $S$ be a regular Noetherian scheme, let $n\ge1$ be invertible on $S$, and let $\tau\colon\mathcal T\to S$ be a gerbe banded by $\mu_n$. Then every class in $H^2_{\mathrm{fppf}}(\mathcal T,\GG)$ is represented.
\end{corollary}
\begin{proof}
The same local computation gives
\[
        R^1\tau_*\GG=\mathbf Z/n,\qquad R^2\tau_*\GG=0.
\]
Over a strictly henselian local ring $A$, the group is cyclic and degree two of its units complex is $A^\times/(A^\times)^n=0$ by Hensel's lemma.

Leray maps a class in $H^2_{\mathrm{fppf}}(\mathcal T,\GG)$ to $H^1_{\et}(S,\mathbf Z/n)$. Pass to the finite \'etale torsor defined by this image. The pulled-back class comes from the new base, where Theorem~\ref{regular} supplies an Azumaya representative. Finite locally free descent in \S\ref{twisted_descent} proves the assertion.
\end{proof}

\section{Boundaries and examples}\label{singular}

The following examples describe the roles of affine boundaries, interpolation, finite covers and stabilizers in the construction.

\subsection{Affine boundaries and extension classes}

\begin{example}[The affine plane with doubled origin]\label{doubled_origin}
Glue two copies of $\mathbb A^2_k$ along the complements of their origins. For the first affine plane $U$ in the resulting smooth nonseparated scheme, the divisor $D$ is zero and $V$ is the whole scheme. The retraction of Lemma~\ref{retract} sends both origins to the origin of $U$.

Thus $V\setminus U$ consists of the second origin. Lemma~\ref{transport} describes how reflexive sheaves extend across it, and Theorem~\ref{regular} gives Brauer equality on this scheme.
\end{example}

\begin{example}[Reduction of extension classes]\label{extapprox}
Let $A=\C[[s,t]]$ and $\fm=(s,t)$. There are two extensions of $A/(s)$ by $A$ whose classes have the same image in $\Ext^1_A(A/(s),A)/\fm\Ext^1_A(A/(s),A)$ and whose middle modules are not isomorphic.
\end{example}
\begin{proof}
We have $\Ext^1_A(A/(s),A)=A/(s)$. The classes $0$ and $t$ have the same image modulo the maximal ideal. The split extension has middle module $A\oplus A/(s)$, which has torsion. The class $t$ has middle module
\[
    A^2/A(-t,s)\simeq(s,t),
\]
which is torsion-free.
\end{proof}

Lemma~\ref{swap} preserves the completed middle module by interpolating a split inclusion. Lemma~\ref{tor} uses the residue of the extension class to preserve local freeness through the two connecting maps on Tor.

\subsection{Finite covers and algebraic spaces}

A quasi-compact quasi-separated algebraic space admits a finite surjection from a scheme \cite[Tag 09YC]{Stacks}. Theorem~\ref{modulecover} also requires affine Cartier complements on the source and a coherent module with locally free pushforward. The next example concerns finite flat integral refinements of a given cover.

\begin{example}[A finite cover with no flat integral refinement]\label{finite_refinement}
There is a finite dominant morphism from a normal integral scheme to affine three-space which admits no finite dominant integral refinement that is flat over affine three-space.
\end{example}
\begin{proof}
Over $\C$, take the affine cone over $C\times\mathbf P^1$, where $C$ is an elliptic curve, using the full section ring of a sufficiently high power of a very ample line bundle. Its ring $B$ is a normal three-dimensional domain generated in degree one.

For normality, view the full section ring of the Cartier divisor inside the rational function field with one variable. It is defined by the valuation inequalities at each prime divisor and the nonnegative-degree condition. These conditions make it integrally closed. Passing to a sufficiently high power of the line bundle gives generation in degree one.

Let $\mathfrak n$ be the vertex. The homogeneous \v Cech complex on degree-one generators gives
\[
   H^2_{\mathfrak n}(B)_0
     =H^1(C\times\mathbf P^1,\OO)\ne0 .
\]
Thus $B$ is not Cohen--Macaulay at the vertex. Noether normalization gives a finite map from the cone to affine three-space.

Suppose a finite dominant integral refinement were flat over that affine space. Its ring would be projective over the polynomial ring. Since $B$ is normal and the characteristic is zero, the normalized field trace retracts the refinement ring onto $B$. Thus $B$ would also be projective over the polynomial ring, and hence Cohen--Macaulay. This is a contradiction.
\end{proof}

The coherent-module condition in Theorem~\ref{modulecover} can be considered without choosing a finite flat integral refinement.

\begin{remark}\label{higher_spaces}
For a higher-dimensional regular algebraic space, morphisms and extension classes constructed on an \'etale chart require descent to the space. In the proper case, a projective modification can have exceptional image of dimension at least two. This image can contribute to the $H^2$-obstruction to globalizing extensions.

A positive-dimensional nonfree locus also requires sections of the first Ext sheaf along that locus. These are the additional conditions that arise when extending Theorem~\ref{properthree} to arbitrary dimension.
\end{remark}

\subsection{Regularity}

Over a perfect field, a finite type scheme is smooth exactly when it is regular. Over an imperfect field regularity is weaker. For $k=\mathbf F_p(t)$ and $k'=k(t^{1/p})$, the scheme $\mathbb A^n_{k'}$ is regular and is not smooth over $k$, since base change to $k'$ makes it nonreduced. Theorem~\ref{regular} includes this case and regular schemes of mixed characteristic.

Gabber's theorem also gives Brauer equality for singular schemes with an ample invertible sheaf \cite[Theorem~1.1]{dJ}. The construction here uses regularity through finite projective dimension. In the following example of Edidin, Hassett, Kresch and Vistoli \cite[Corollary~3.11]{EHKV}, the module defining the nonrepresentable class has periodic syzygies.

\begin{example}[The doubled quadric cone]\label{counter}
Let $A=\C[x,y,z]/(xy-z^2)$, $S=\Spec A$, $\mathfrak n=(x,y,z)$ and $U=S\setminus\{\mathfrak n\}$. Let $X$ be the union of two copies of $S$ glued by the identity on $U$. Then $X$ is normal and nonseparated and has an element of order two in $\Brp(X)$ with no Azumaya representative.
\end{example}
\begin{proof}
The cone is a hypersurface with its only singularity at the vertex, so it is normal by Serre's criterion. The two distinct extensions of the same map on $U$ show that $X$ is nonseparated.

Let $I=(x,z)$ and $L=\widetilde I|_U$. On $D(x)$ the ideal is the unit ideal, and on $D(y)$ it is generated by $z$. These opens cover $U$. Since $I^2=x\mathfrak n$, multiplication gives
\[
                       L^{\otimes2}\simeq(x)|_U\simeq\OO_U.
\]

Put $R=A_{\mathfrak n}$ and $U_R=\SpecR\setminus\{\mathfrak nR\}$. The ideal $I_R$ is torsion-free. Its depth is two by the exact sequence with middle term $R$ and quotient $R/I_R=\C[y]_{(y)}$. Thus $I_R$ is reflexive and $\Gamma(U_R,L)=I_R$ by Hartogs extension.

The images of $x,z$ in $I_R/\mathfrak nI_R$ are independent, as one sees in $\mathfrak n/\mathfrak n^2$. Hence $I_R^{\op r}$ requires $2r$ generators. If $L^{\op r}|_{U_R}$ were trivial for some $r>0$, taking sections would give $I_R^{\op r}\simeq R^r$, a contradiction.

The same ideal has periodic syzygies. In the minimal cover $R^2\to I_R$, $(a,b)\mapsto ax+bz$, projection to $b$ identifies the kernel with $I_R$. Indeed, reduction modulo $x$ shows that $bz\in(x)$ exactly when $b\in(x,z)$, and then $a$ is unique because $x$ is a nonzerodivisor. Thus $\Omega I_R\simeq I_R$.

The Mayer--Vietoris boundary sends $L\in\Pic(U)$ to a class $\alpha\in H^2_{\et}(X,\GG)$ killed by two. Glue two neutral $\GG$-gerbes on the copies of $S$ by the automorphism on $U$ given by tensoring with $L$. This presents the boundary gerbe up to sign.

A weight-one bundle of rank $r>0$ on this gerbe would give two bundles on $S$ whose restrictions to $U$ differ by tensoring with $L$ or $L^{-1}$. Both bundles become free over $\Spec R$. Their comparison on $U_R$ would therefore give $L^{\op r}\simeq\OO_{U_R}^r$, which was excluded above. Hence $\alpha$ has no Azumaya representative. In particular it is nonzero, so its order is two.
\end{proof}

Products with affine space give the same failure in every dimension at least two: restriction along the zero section would recover a representative on the surface. Separated geometrically normal algebraic surfaces satisfy Brauer equality by \cite{Schroer}, and all separated algebraic surfaces of finite type over a field satisfy it by \cite[Corollary~4]{Mathur}. Example~\ref{counter} exhibits the effect of nonseparated gluing.

\subsection{Stabilizers}

The following example is a specialization of \cite[Lemmas~4.2--4.3 and Theorem~4.4]{ShinStacks}. The central-extension construction gives explicit nonzero torsion classes.

\begin{example}[An abelian classifying stack]\label{ba}
If $A$ is a positive-dimensional complex abelian variety, then $\Br(BA)=0$ and $\Brp(BA)\ne0$.
\end{example}
\begin{proof}
An Azumaya algebra on $BA$ is a matrix algebra over the point with a descent homomorphism $A\to\operatorname{PGL}_r$. Properness and connectedness of $A$, together with affineness of the target, make this homomorphism trivial. Thus $\Br(BA)=0$.

Choose $n>1$ and a nontrivial character $\chi\colon A[n]\to\GG$. Push out the multiplication-by-$n$ sequence by $\chi$:
\[
  1\to\GG\to\widetilde A=
  (A\times\GG)/\{(h,\chi(h)^{-1})\mid h\in A[n]\}
          \to A\to1.
\]
The gerbe $B\widetilde A\to BA$ has class killed by $n$, since pushing out again by the $n$-th power map kills $\chi$.

A neutralization would give a weight-one line, or a character of $\widetilde A$ restricting to the identity on the central $\GG$. Its pullback to $A\times\GG$ would be trivial on $A$ and the identity on $\GG$. This contradicts triviality on the displayed subgroup. The class is therefore nonzero, and $\Brp(BA)\ne0$. Finally, $BA$ is smooth because the point gives a smooth atlas.
\end{proof}

For split tori, Proposition~\ref{torus} obtains Azumaya representatives by descent from the base. The central extensions in Example~\ref{ba} give nonzero torsion classes outside the Azumaya Brauer group of a smooth classifying stack.

\end{document}